\documentclass[11pt]{amsart}
\usepackage{amssymb,amsmath,mathtools,booktabs}
\usepackage{array}
\usepackage{float}
\usepackage[margin=1in]{geometry}
\usepackage{tikz}
\usetikzlibrary{calc,shapes.geometric}
\usepackage{pgfplots}
\pgfplotsset{compat=newest}
\usepgfplotslibrary{fillbetween}

\definecolor{unknownK}{gray}{0.90}
\definecolor{ruledBefore}{RGB}{236,170,166}
\definecolor{ruledNow}{RGB}{194,44,40}
\definecolor{holdsK}{RGB}{32,215,72}

\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}
\usepackage{enumitem}
\usepackage[all]{hypcap}
\hypersetup{pdftitle={Expanded Version of "The Genin-Khesin-Tabachnikov (2007) conjecture is true"},pdfauthor={Dave Goel}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem*{conjecture}{Conjecture}
\theoremstyle{remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\RP}{\mathbb{RP}}
\newcommand{\GLp}{\mathrm{GL}_+(2,\R)}
\newcommand{\id}{\mathrm{id}}
\newcommand{\dir}{\operatorname{dir}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\intr}{\operatorname{int}}

\title[Expanded Version of ``The Genin--Khesin--Tabachnikov (2007) conjecture is true'']{Expanded Version of ``The Genin--Khesin--Tabachnikov (2007) conjecture is true''}
\author{Dave Goel}

\skip\footins=7pt plus 11pt minus 3pt

\begin{document}

\maketitle
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_genin-khesin-tabachnikov-2007-conjecture/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-11-30, 15:26 UTC} --- v1.04: \href{https://doi.org/10.5281/zenodo.24684157}{doi:10.5281/zenodo.24684157} (latest \href{https://doi.org/10.5281/zenodo.24684156}{24684156}) $\cdot$ \href{https://hexagonmath.org/2611.01480}{Hexagon 2611.01480}
\item \textbf{2026-12-01, 19:51 UTC} --- v2.00: \href{https://doi.org/10.5281/zenodo.24728982}{doi:10.5281/zenodo.24728982}
\item \textbf{2026-12-04, 16:38 UTC} --- v2.11: \href{https://doi.org/10.5281/zenodo.24838203}{doi:10.5281/zenodo.24838203}
\item \textbf{2026-12-22, 20:30 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25542631}{doi:10.5281/zenodo.25542631} $\cdot$ \href{https://github.com/david44hello/paper_genin-khesin-tabachnikov-2007-conjecture/tree/expanded-v3}{GitHub v3}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_genin-khesin-tabachnikov-2007-conjecture/tree/v2.00/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32; Palomar entry \texttt{PALOMAR-2026-12-03-000030} v1 at \url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-03-000030&version=1} registers 7 selected statements, for Theorem 1.1 and Corollaries 1.2 and 1.3 of the focused article and for the unit circle as an example, on tag \url{https://github.com/david44hello/paper_genin-khesin-tabachnikov-2007-conjecture/tree/v2.02/lean} ). All 34 checked statements (in the focused article~\cite{GoelFocused}: its Theorem~1.1, Corollaries~1.2 and~1.3, and all numbered lemmas and propositions, three statements on two example curves, and 14 statements from its text) are proved unconditionally using only Lean's three standard axioms. The results that this paper adds to the focused article, among them Theorems~1.1, 1.2, 1.4, and~1.6--1.9, are not formalized in Lean.}
\setcounter{footnote}{2}
\vspace{-18pt}

\begin{center}
\small \href{https://doi.org/10.5281/zenodo.24684157}{November 30, 2026, 15:26 UTC}\textsuperscript{\normalfont 1} \textperiodcentered{} \href{https://mathpreprints.org/GQFWT.ZKNPN}{mathpreprints.org/GQFWT.ZKNPN}
\end{center}
\vspace{-4pt}
\begin{center}
\footnotesize\textbf{NOTE:} This is an expanded version of the more focused article~\cite{GoelFocused}: \url{https://hexagonmath.org/2611.01481}\spacefactor=3000
\end{center}
\vspace{-4pt}

\begin{abstract}
For a strictly convex closed planar curve $\gamma \subset \R^2$ (an oval) and each direction $u \in \RP^1$, intersecting $\gamma$ with lines parallel to $u$ defines an involution $f_u : \gamma \to \gamma$, and every pair $(u,v)$ yields an orientation-preserving circle homeomorphism $F_{u,v} := f_u \circ f_v$. In 2007, Genin, Khesin, and Tabachnikov conjectured that if $\gamma$ is smooth and $F_{u,v}$ is conjugate to a circle rotation for every pair $(u,v)$, then $\gamma$ is an ellipse. Our focused article proves this for $C^5$ ovals by an elementary computer-free argument that assumes only that $f_u$ and $f_{v_2(u)}$ commute for every $u$ ($F_{u,v_2(u)}^2 = \id$, where $v_2(u)$ is the direction of the chord joining the two points of $\gamma$ with supporting lines parallel to $u$).

Here we extend that rigidity theory in four directions. First, less smoothness is needed (still without assuming positive curvature): commuting conjugate involutions force an ellipse already for ovals of class $C^3 \cap H^{7/2}$ ($H^s$: $s$ derivatives in the mean-square Sobolev sense), and the full Genin--Khesin--Tabachnikov hypothesis forces an ellipse a full derivative lower, at $C^2 \cap H^{5/2}$. Second, stability: for a smooth oval with positive curvature whose conjugate involutions nearly commute, the distance to an ellipse is at most an explicit constant (depending on bounds on the oval) times a power of the failure to commute; for $C^\infty$ ovals the exponent of that power can be taken as near $1/4$ as wished ($1/2$ for the centrally symmetrized oval), and an explicit two-harmonic family shows that no larger exponent is possible. Third, rough ovals (without assuming smoothness or positive curvature): commuting conjugate involutions rule out corners ($C^0 \Rightarrow C^1$), centrally symmetric $C^0$ ovals with that property are ellipses, any $C^0$ oval with one atomless full-support measure (no point has mass, every arc has mass) preserved by all $f_u$ is an ellipse, and under either condition above (commuting conjugate involutions, or the full Genin--Khesin--Tabachnikov hypothesis), the points where $\gamma$ lacks the matching smoothness ($C^3 \cap H^{7/2}$ or $C^2 \cap H^{5/2}$, respectively) cannot form a non-empty nowhere-dense set (for example, finitely many points or a Cantor set). Fourth, in all dimensions $d \ge 3$, the same hypotheses on every $2$-plane section through one interior point force an ellipsoid.

Our focused article proves $C^5$ order-$2$ rigidity, thereby settling the conjecture for $C^5$ ovals, and derives projective and Lorentz corollaries; this paper extends these results by self-contained proofs.\footnotemark[2]
\end{abstract}

\section{Introduction and main results}\label{sec:exp-intro}

A \emph{strictly convex planar oval} $\gamma \subset \R^2$ is the boundary of a compact strictly convex planar domain with non-empty interior (containing no line segments; we make \emph{no a priori assumption} of strictly positive curvature $\kappa > 0$). For each direction $u \in \RP^1$, intersections of $\gamma$ with lines parallel to $u$ define an involution $f_u : \gamma \to \gamma$ fixing the unique pair of $u$-supporting points $A_u, B_u \in \gamma$ (the $u$-tangency points). For any pair $(u,v) \in \RP^1 \times \RP^1$, the composition $F_{u,v} := f_u \circ f_v : \gamma \to \gamma$ is an orientation-preserving circle homeomorphism. The chord $A_u B_u$ is the \emph{affine diameter} conjugate to $u$, and its direction $v_2(u) := \dir(A_u B_u) \neq u$ is \emph{conjugate} to $u$ (denoted $v(u)$ in the focused article~\cite{GoelFocused}; the subscript~$2$ here distinguishes it from the order-$4$ partner directions $v_4^\pm(u)$ introduced below).

\begin{figure}[t!]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[x=0.92cm, y=1cm, font=\small, >=stealth]
  \node[anchor=west, font=\small\bfseries] at (0, 11.55) {(A) Oval rigidity, quantitative stability, and higher dimensions: Before vs.\ After};

  \node[anchor=east, font=\footnotesize\bfseries] at (3.85, 10.90) {What is assumed};
  \node[font=\footnotesize\bfseries] at (6.725, 10.90) {Before this work (2007--2026)};
  \node[font=\footnotesize\bfseries] at (13.40, 10.90) {After this work};

  \node[anchor=east, align=right, font=\footnotesize\bfseries] at (3.85, 10.00) {Conjugate pairs commute\\[-1pt]\scriptsize($F_{u,v_2(u)}^2=\id$, no $\kappa>0$ assumed)};
  \fill[unknownK, draw=black!55, densely dashed, rounded corners=2pt] (4.00, 9.57) rectangle (9.45, 10.43);
  \node[font=\scriptsize\bfseries, text=black!75, align=center] at (6.725, 10.00) {OPEN for general ovals\\[-1pt]\textnormal{(centrally symmetric only \cite{GKT2007,Tabachnikov2022})}};
  \draw[->, very thick, holdsK!55!black] (9.60, 10.00) -- (10.02, 10.00);
  \fill[holdsK!68, draw=holdsK!50!black, thick, rounded corners=2pt] (10.15, 9.57) rectangle (16.65, 10.43);
  \node[font=\scriptsize\bfseries, text=black, align=center] at (13.40, 10.00) {PROVED at $C^3 \cap H^{7/2}$\\[-1pt]\textnormal{(Thm.\ \ref{thm:exp-q2}; $C^5$ case also in \cite{GoelFocused})}};

  \node[anchor=east, align=right, font=\footnotesize\bfseries] at (3.85, 8.90) {Full 2007 conjecture\\[-1pt]\scriptsize(all direction pairs $(u,v)$)};
  \fill[unknownK, draw=black!55, densely dashed, rounded corners=2pt] (4.00, 8.47) rectangle (9.45, 9.33);
  \node[font=\scriptsize\bfseries, text=black!75, align=center] at (6.725, 8.90) {OPEN since 2007\\[-1pt]\textnormal{unsolved even for real-analytic ovals}};
  \draw[->, very thick, holdsK!55!black] (9.60, 8.90) -- (10.02, 8.90);
  \fill[holdsK!68, draw=holdsK!50!black, thick, rounded corners=2pt] (10.15, 8.47) rectangle (16.65, 9.33);
  \node[font=\scriptsize\bfseries, text=black, align=center] at (13.40, 8.90) {PROVED at $C^2 \cap H^{5/2}$\\[-1pt]\textnormal{(Thm.\ \ref{thm:exp-gkt})}};

  \node[anchor=east, align=right, font=\footnotesize\bfseries] at (3.85, 7.80) {Quantitative stability\\[-1pt]\scriptsize($\kappa > 0$, commutes up to $\varepsilon$)};
  \fill[unknownK, draw=black!55, densely dashed, rounded corners=2pt] (4.00, 7.37) rectangle (9.45, 8.23);
  \node[font=\scriptsize\bfseries, text=black!75, align=center] at (6.725, 7.80) {None known to us\\[-1pt]\textnormal{(exact rigidity was open)}};
  \draw[->, very thick, holdsK!55!black] (9.60, 7.80) -- (10.02, 7.80);
  \fill[holdsK!68, draw=holdsK!50!black, thick, rounded corners=2pt] (10.15, 7.37) rectangle (16.65, 8.23);
  \node[font=\scriptsize\bfseries, text=black, align=center] at (13.40, 7.80) {PROVED: within $C\varepsilon^{\frac{k-1}{4(k+1)}}$ of ellipse\\[-1pt]\textnormal{(Thm.\ \ref{thm:exp-stab}; unbeatable limit $1/4$, Prop.\ \ref{prop:exp-extremal})}};

  \node[anchor=east, align=right, font=\footnotesize\bfseries] at (3.85, 6.62) {Rough ovals (commuting\\[-1pt]\scriptsize pairs, or invariant measure)};
  \fill[unknownK, draw=black!55, densely dashed, rounded corners=2pt] (4.00, 6.04) rectangle (9.45, 7.20);
  \node[font=\scriptsize\bfseries, text=black!75, align=center] at (6.725, 6.62) {Stated for smooth ovals \cite{GKT2007,Tabachnikov2022}:\\[-1pt]\textnormal{symmetry (needs no smoothness) or}\\[-1pt]\textnormal{common coordinate; corners untreated}};
  \draw[->, very thick, holdsK!55!black] (9.60, 6.62) -- (10.02, 6.62);
  \fill[holdsK!68, draw=holdsK!50!black, thick, rounded corners=2pt] (10.15, 6.04) rectangle (16.65, 7.20);
  \node[font=\scriptsize\bfseries, text=black, align=center] at (13.40, 6.62) {PROVED (Thms.\ \ref{thm:exp-c0c1}--\ref{thm:exp-sing})\\[-1pt]\textnormal{No corners; symmetric/measure $\Rightarrow$ ellipse;}\\[-1pt]\textnormal{no non-empty nowhere-dense singular set}};

  \node[anchor=east, align=right, font=\footnotesize\bfseries] at (3.85, 5.44) {Higher dimensions $\R^d$\\[-1pt]\scriptsize($d \ge 3$, commuting $2$-sections)};
  \fill[unknownK, draw=black!55, densely dashed, rounded corners=2pt] (4.00, 5.01) rectangle (9.45, 5.87);
  \node[font=\scriptsize\bfseries, text=black!75, align=center] at (6.725, 5.44) {No result: classical step to $\R^d$\\[-1pt]\textnormal{\cite{Burton1976,Busemann1955} needed the planar theorem}};
  \draw[->, very thick, holdsK!55!black] (9.60, 5.44) -- (10.02, 5.44);
  \fill[holdsK!68, draw=holdsK!50!black, thick, rounded corners=2pt] (10.15, 5.01) rectangle (16.65, 5.87);
  \node[font=\scriptsize\bfseries, text=black, align=center] at (13.40, 5.44) {PROVED (Cor.\ \ref{cor:exp-rd})\\[-1pt]\textnormal{ellipsoid rigidity via planar theorem}};

  \draw[black!25, thick] (0, 4.45) -- (16.65, 4.45);

  \node[anchor=west, font=\small\bfseries] at (0, 3.92) {(B) Smoothness thresholds of our method for general (non-symmetric) ovals: Before vs.\ After};

  \node[anchor=east, font=\footnotesize\bfseries] at (1.85, 3.00) {Before:};
  \fill[unknownK, draw=black!55, densely dashed] (2.05, 2.65) rectangle (16.60, 3.35);
  \node[font=\footnotesize\bfseries, text=black!75] at (9.325, 3.00) {OPEN across all smoothness classes (including $C^\infty$ and real-analytic $C^\omega$)};

  \node[anchor=east, font=\footnotesize\bfseries] at (1.85, 1.85) {After:};
  \fill[unknownK, draw=black!55, densely dashed] (2.05, 1.45) rectangle (5.85, 2.25);
  \node[font=\scriptsize, text=black!75, align=center] at (3.95, 1.85) {Open\\[-1pt](no corners, Thm.\ \ref{thm:exp-c0c1})};
  \fill[teal!28, draw=teal!65!black, thick] (5.85, 1.45) rectangle (9.55, 2.25);
  \node[font=\scriptsize\bfseries, text=black, align=center] at (7.70, 1.85) {Full conjecture\\[-1pt]\textnormal{Thm.\ \ref{thm:exp-gkt} ($C^2\!\cap\!H^{5/2}$)}};
  \fill[holdsK!72, draw=holdsK!50!black, thick] (9.55, 1.45) rectangle (16.60, 2.25);
  \node[font=\scriptsize\bfseries, text=black, align=center] at (13.075, 1.85) {Conjugate pairs \& conjecture\\[-1pt]\textnormal{Thm.\ \ref{thm:exp-q2} ($C^3\!\cap\!H^{7/2}$ to $C^\omega$; $C^5$ in \cite{GoelFocused})}};

  \draw[->, thick] (1.95, 1.05) -- (16.75, 1.05);
  \foreach \x/\lab in {2.05/$C^0$, 3.95/$C^1$, 5.85/$C^2\!\cap\!H^{5/2}$, 9.55/$C^3\!\cap\!H^{7/2}$, 11.90/$C^5$, 14.25/$C^\infty$, 16.60/$C^\omega$} {
    \draw[thick] (\x, 0.95) -- (\x, 1.15);
    \node[anchor=north, font=\scriptsize] at (\x, 0.90) {\lab};
  }
  \node[anchor=north, font=\scriptsize\itshape, text=black!65] at (9.325, 0.36) {Increasing smoothness of the oval $\gamma$ (no a priori $\kappa > 0$ assumption; non-empty nowhere-dense singular sets excluded by Thm.\ \ref{thm:exp-sing})};

  \node[anchor=west, font=\scriptsize\bfseries] at (0.0, -0.315) {Panel (B):};
  \fill[holdsK!72, draw=holdsK!50!black, thick] (2.15, -0.45) rectangle (2.60, -0.18);
  \node[anchor=west, font=\scriptsize] at (2.70, -0.315) {Proved (conjugate pairs \& conj.)};
  \fill[teal!28, draw=teal!65!black, thick] (8.35, -0.45) rectangle (8.80, -0.18);
  \node[anchor=west, font=\scriptsize] at (8.90, -0.315) {Proved (full conjecture)};
  \fill[unknownK, draw=black!55, densely dashed] (13.30, -0.45) rectangle (13.75, -0.18);
  \node[anchor=west, font=\scriptsize] at (13.85, -0.315) {Open / unknown};
\end{tikzpicture}%
}
\caption{Summary of results in this expanded preprint compared to the state of the art before this work. \textbf{(A)}~Extensions of the $C^5$ rigidity theorem of~\cite{GoelFocused} across four directions---Sobolev smoothness thresholds ($H^s$: $s$ derivatives in the mean-square sense; $C^3 \cap H^{7/2}$ under commuting conjugate involutions and $C^2 \cap H^{5/2}$ under the full 2007 conjecture), quantitative stability on positively curved $C^{2k+3}$ ovals, global rough-oval ($C^0$) and singularity-propagation theorems, and $\R^d$ ($d\ge 3$) ellipsoid rigidity via $2$-plane sections---while smoothness below $C^2 \cap H^{5/2}$ remains open. \textbf{(B)}~Smoothness spectrum for general non-symmetric ovals: previously open across all smoothness classes, now proved down to $C^3 \cap H^{7/2}$ (commuting conjugate pairs alone) and $C^2 \cap H^{5/2}$ (the full conjecture, or commuting conjugate pairs together with the order-$4$ partner directions of Section~\ref{sec:exp-gkt}).}
\label{fig:exp-before-after}
\end{figure}

This circle map arises in several settings: Fritz John's~\cite{John1941} analysis of the Dirichlet problem for the hyperbolic wave equation $\phi_{xy} = 0$, Sobolev's~\cite{Sobolev1954} equation for fluid oscillations in a rotating tank, Arnold's~\cite{Arnold1999} work on Hilbert's thirteenth problem, Weinstein's~\cite{Weinstein1996} conformal invariants of Lorentz disks, and chess billiards~\cite{HanusaMahankali2021,NogueiraTroubetzkoy2022}. Genin, Khesin, and Tabachnikov~\cite[Section~7]{GKT2007} (see also Khesin and Tabachnikov~\cite{KhesinTabachnikov2009}) identified $F_{u,v}$ with the null-billiard map of a planar oval in Minkowski space (for an ellipse, the flat limit of geodesic flow on a triaxial Lorentzian ellipsoid) and posed the following rigidity problem~\cite[Conjecture~7.1]{GKT2007}, later featured in the CIRM open-problems collection~\cite[Tabachnikov, Problem~2, Question~1]{CIRM2022} and restated by Tabachnikov~\cite[Conjecture~1]{Tabachnikov2022}---a Lorentzian counterpart to the classical Birkhoff--Poritsky billiard conjecture~\cite{BialyMironov2022,KaloshinSorrentino2018}:
\begin{quote}\itshape
\textup{\textbf{Conjecture (Genin--Khesin--Tabachnikov, 2007; ``GKT'' below).}} Let $\gamma \subset \R^2$ be a smooth strictly convex oval such that, for every pair of directions $(u,v)$, the circle map $F_{u,v} : \gamma \to \gamma$ is conjugate to a circle rotation. Then $\gamma$ is an ellipse.
\end{quote}
Prior work proved this only under a single common conjugating coordinate~\cite[Theorem~7.2]{GKT2007} or central symmetry~\cite[Theorem~3]{Tabachnikov2022} (expanding~\cite{GKT2007}), and proved a projective version~\cite[Theorem~2]{Tabachnikov2022} that assumes rotation conjugacy of $\sigma_P \circ \sigma_Q$ ($\sigma_P$: the chord involution through an outside point $P$) for \emph{all} outside points $P, Q$ whose line misses $\gamma$. The proofs of~\cite[Theorem~7.2]{GKT2007} and~\cite[Theorem~3]{Tabachnikov2022} already show that the hypothesis of the conjecture makes conjugate chord involutions commute, and that conjugacy of directions is then mutual: $v_2(v_2(u)) = u$ (which, as noted in~\cite{GKT2007}, makes $\gamma$ a Blaschke $P$-curve~\cite{Blaschke1956}).

In our focused article~\cite{GoelFocused}, we gave a short, self-contained, computer-free proof settling the conjecture for all $C^5$ ovals from commuting conjugate involutions $F_{u,v_2(u)}^2 = \id$ alone. The present expanded preprint develops the regularity, quantitative stability, $C^0$, and higher-dimensional theory by self-contained, computer-free proofs. In plain words: (1)~the same conclusion holds for much rougher ovals (down to $C^3 \cap H^{7/2}$ and $C^2 \cap H^{5/2}$); (2)~if a smooth oval with positive curvature satisfies the commuting property only up to a small error, it is close to an ellipse, with explicit bounds whose exponents approach, as the smoothness grows, the unimprovable limits $1/4$ (the oval) and $1/2$ (the centrally symmetrized oval); (3)~merely continuous ovals with commuting conjugate involutions have no corners, centrally symmetric ones are ellipses, and so is any oval whose chord involutions all preserve one atomless full-support measure; and (4)~the result carries over to ellipsoids in three and more dimensions.

\subsection{Sobolev regularity rigidity}

For $k \ge 0$, write $f \in C^k \cap H^{k+1/2}(S^1)$ (where $S^1 := \R/2\pi\Z$) if $f \in C^k(S^1)$ and $f^{(k)} \in H^{1/2}(S^1)$, i.e., $\sum_{n \in \Z} |n|^{2k+1} |\hat{f}_n|^2 < \infty$; an oval $\gamma \subset \R^2$ belongs to $C^k \cap H^{k+1/2}$ if its arc-length parameterization does.

\begin{theorem}[Order-$2$ conjugate rigidity at $C^3 \cap H^{7/2}$]\label{thm:exp-q2}
Let $\gamma \subset \R^2$ be a strictly convex planar oval of class $C^3 \cap H^{7/2}$ in arc-length parameterization (in particular, any $C^{3,\alpha}$ oval with $\alpha \in (1/2, 1]$, any $C^{3,1}$, $C^4$, $C^5$, or $C^\infty$ oval, any $H^4$ oval, or any $H^s$ oval with $s > 7/2$; no a priori $\kappa > 0$ assumption is needed). If $F_{u,v_2(u)}^2 = \id$ for every $u \in \RP^1$, then $\gamma$ is an ellipse.
\end{theorem}

The proof of Theorem~\ref{thm:exp-q2} (Section~\ref{sec:exp-thm1}) uses only elementary $L^2 \times L^2$ commutator estimates and Fourier dominated convergence, without maximal functions or external results. Bringing in the two unique order-$4$ directions $v_4^\pm(u)$ where $F_{u,v}^2(A_u) = B_u$ (Lemma~\ref{lem:exp-v4}) lowers the regularity threshold of our method by a \emph{full derivative}:

\begin{theorem}[Genin--Khesin--Tabachnikov conjecture at $C^2 \cap H^{5/2}$]\label{thm:exp-gkt}
Let $\gamma \subset \R^2$ be a strictly convex planar oval of class $C^2 \cap H^{5/2}$ in arc-length parameterization (in particular, any $C^{2,\alpha}$ oval with $\alpha \in (1/2, 1]$, any $C^{2,1}$ or $C^3$ oval, any $H^3 = W^{3,2}$ oval, or any $H^s$ oval with $s > 5/2$; no a priori $\kappa > 0$ assumption is needed). Suppose that for every $u \in \RP^1$, $F_{u,v_2(u)}^2 = \id$ and $F_{u,v_4^\pm(u)}^4 = \id$ for the two unique directions $v_4^\pm(u)$ where $F_{u,v}^2(A_u) = B_u$. In particular, this holds whenever $F_{u,v} : \gamma \to \gamma$ is topologically or smoothly conjugate to a circle rotation for every pair $(u,v)$. Then $\gamma$ is an ellipse.
\end{theorem}

Indeed, $F_{u,v_2(u)}$ interchanges $A_u$ and $B_u$, so if it is conjugate to a circle rotation then $F_{u,v_2(u)}^2 = \id$ (see the proofs of~\cite[Theorem~7.2]{GKT2007} and~\cite[Theorem~3]{Tabachnikov2022}); for $F_{u,v_4^\pm(u)}^4 = \id$, see Lemma~\ref{lem:exp-v4}.

Notice that $C^2 \cap H^{5/2}$ is strictly larger than $H^3 \cup \bigcup_{\alpha > 1/2} C^{2,\alpha}$, as witnessed by the lacunary oval with support function $h(\theta) = 1 + \varepsilon \sum_{k=1}^\infty k^{-\beta} 2^{-5k/2} \cos(2^k \theta)$ for $\beta \in (1/2, 1]$ and small $\varepsilon > 0$. In the proof of Theorem~\ref{thm:exp-gkt} (Section~\ref{sec:exp-gkt}), the $C^{2,\alpha}$ ($\alpha > 1/2$) subcase requires no maximal operators at all, while the general endpoint $C^2 \cap H^{5/2}$ invokes only the classical $L^2$-boundedness of the centered Hardy--Littlewood maximal operator on $S^1$~\cite{Stein1970}.

\begin{corollary}[Projective conic and Lorentz null-billiard rigidity at both endpoints]\label{cor:exp-proj-lorentz}
The following geometric rigidity consequences hold at both Sobolev endpoints:
\begin{enumerate}
\item[\textup{(a)}] Let $\ell \subset \RP^2$ be a projective line and let $\gamma \subset \RP^2 \setminus \ell$ bound a compact strictly convex domain in the affine plane $\RP^2 \setminus \ell$. For $P \in \ell$, let $\sigma_P : \gamma \to \gamma$ be the pencil involution through $P$ and $Q(P) \in \ell$ the point where the line through the two tangency points from $P$ to $\gamma$ meets $\ell$. If either (i)~$\gamma \in C^3 \cap H^{7/2}$ (or has nowhere-dense non-$(C^3 \cap H^{7/2})$ singular set) and $\sigma_P \circ \sigma_{Q(P)} = \sigma_{Q(P)} \circ \sigma_P$ for all $P \in \ell$, or (ii)~$\gamma \in C^2 \cap H^{5/2}$ (or has nowhere-dense non-$(C^2 \cap H^{5/2})$ singular set) and $\sigma_P \circ \sigma_Q$ is topologically conjugate to a rotation for all $P,Q \in \ell$, then $\gamma$ is a projective conic.
\item[\textup{(b)}] Let $\gamma \subset \R^2$ be a strictly convex planar oval. If either (i)~$\gamma \in C^3 \cap H^{7/2}$ and for every Lorentzian metric with constant coefficients on $\R^2$ whose null directions $(u, v_2(u))$ are conjugate for $\gamma$, every lightlike billiard orbit avoiding tangency points is $4$-periodic, or (ii)~$\gamma \in C^2 \cap H^{5/2}$, every lightlike orbit avoiding tangency points is $4$-periodic for every conjugate null pair $(u, v_2(u))$, and every lightlike orbit avoiding tangency points is $8$-periodic for the two order-$4$ null pairs $(u, v_4^\pm(u))$, then $\gamma$ is an ellipse.
\end{enumerate}
\end{corollary}

\begin{proof}
For (a), send $\ell$ to the line at infinity via $T \in \mathrm{PGL}(3,\R)$; since $T|_{\RP^2 \setminus \ell}$ is a real-analytic diffeomorphism preserving local regularity and nowhere-dense singular sets while mapping $\sigma_P \mapsto f_u$ and $Q(P) \mapsto v_2(u)$, Theorems~\ref{thm:exp-q2}, \ref{thm:exp-gkt}, and~\ref{thm:exp-sing} imply $T(\gamma)$ is an ellipse. For (b), every distinct pair $(u,v)$ is the null cone of a Lorentzian metric with constant coefficients, and two consecutive lightlike reflections act as $F_{u,v}$; $4$-periodicity (resp.\ $8$-periodicity) off the at most countable set of points whose orbits ever meet a tangency point extends to $F_{u,v}^2 = \id$ (resp.\ $F_{u,v}^4 = \id$) everywhere on $\gamma$ by continuity, and Theorems~\ref{thm:exp-q2} and~\ref{thm:exp-gkt} conclude.
\end{proof}

\subsection{Asymptotically sharp quantitative stability}

For a strictly convex oval $\gamma$ with outer-normal Gauss parameterization $\theta \mapsto \gamma(\theta)$ ($\theta \in S^1$, $e(\theta) := (\cos\theta, \sin\theta)$), let $h_\gamma(\theta) := \gamma(\theta)\cdot e(\theta)$ be its support function, $w(\theta) := h_\gamma(\theta) + h_\gamma(\theta+\pi)$ its width, $R(\theta) := h_\gamma(\theta) + h_\gamma''(\theta)$ its radius of curvature (when $\gamma \in C^2$ with $\kappa > 0$), and $\tilde{\gamma}(\theta) := \frac{1}{2}(\gamma(\theta) - \gamma(\theta+\pi))$ its central symmetrization. Measure its conjugate commutation defect by
\[
\delta_{\mathrm{comm}}(\gamma) := \sup_{u \in \RP^1,\, P \in \gamma} \bigl\|F_{u,v_2(u)}^2(P) - P\bigr\|.
\]

\begin{theorem}[Asymptotically sharp explicit quantitative stability]\label{thm:exp-stab}
Fix an integer $k \ge 2$, and let $\gamma \subset \R^2$ be a $C^{2k+3}$ strictly convex oval with bounded geometry $\mathcal{G}_k := (M_k, R_{\min}, R_{\max}, w_{\min})$, meaning $\|h_\gamma\|_{C^{2k+3}(S^1)} \le M_k$, $0 < R_{\min} \le R \le R_{\max}$, and width $w \ge w_{\min} > 0$. There exist explicitly computable constants $\varepsilon_0(\mathcal{G}_k) > 0$ and $C_k(\mathcal{G}_k) > 0$ (with no compactness arguments) such that whenever $\delta_{\mathrm{comm}}(\gamma) \le \varepsilon \le \varepsilon_0$, there exists an ellipse $\mathcal{E} \subset \R^2$ (and $\tilde{\mathcal{E}}$, the translate of $\mathcal{E}$ centered at~$0$) satisfying
\[
\bigl\|h_\gamma - h_{\mathcal{E}}\bigr\|_{C^2(S^1)} \le C_k\,\varepsilon^{\frac{k-1}{4(k+1)}}
\qquad\text{and}\qquad
\bigl\|h_{\tilde{\gamma}} - h_{\tilde{\mathcal{E}}}\bigr\|_{C^2(S^1)} \le C_k\,\varepsilon^{\frac{k-1}{2(k+1)}}.
\]
In particular: \textup{(i)}~at $k = 2$ ($C^7$ ovals), $\|h_\gamma - h_{\mathcal{E}}\|_{C^2} \le C_2\varepsilon^{1/12}$ and $\|h_{\tilde{\gamma}} - h_{\tilde{\mathcal{E}}}\|_{C^2} \le C_2\varepsilon^{1/6}$; \textup{(ii)}~for $C^\infty$ ovals, every $\eta > 0$ yields $\|h_\gamma - h_{\mathcal{E}}\|_{C^2} \le C_\eta\varepsilon^{\frac{1}{4}-\eta}$ and $\|h_{\tilde{\gamma}} - h_{\tilde{\mathcal{E}}}\|_{C^2} \le C_\eta\varepsilon^{\frac{1}{2}-2\eta}$ for $\varepsilon \le \varepsilon_0(\eta)$.
\end{theorem}

No stability exponents can exceed the limits $(\frac{1}{4}, \frac{1}{2})$, even for real-analytic ovals:

\begin{proposition}[Analytic extremal lower bound at exponents $(\frac{1}{4}, \frac{1}{2})$]\label{prop:exp-extremal}
For $|\delta| < \frac{1}{4}$, the explicit real-analytic $3$-fold symmetric strictly convex oval $\gamma_\delta$ with two-harmonic support function
\[
h_\delta(\theta) := 1 + \frac{\delta}{8}\cos(3\theta) - \frac{\delta^2}{64}\cos(6\theta)
\]
satisfies $\inf_{\mathcal{E}}\|h_{\gamma_\delta} - h_{\mathcal{E}}\|_{C^0} \ge \frac{1}{8}|\delta|$ and $\inf_{\mathcal{E}}\|h_{\tilde{\gamma}_\delta} - h_{\mathcal{E}}\|_{C^0} \ge \frac{1}{64}\delta^2 + O(\delta^4)$ over all ellipses $\mathcal{E} \subset \R^2$, yet its conjugate commutation defect vanishes through $O(\delta^3)$, i.e., $\delta_{\mathrm{comm}}(\gamma_\delta) = O(\delta^4)$. Thus no stability exponent can exceed $1/4$ for $\gamma$ or $1/2$ for $\tilde{\gamma}$.
\end{proposition}

\subsection{Global $C^0$, singularity propagation, and $\R^d$ theorems}

In Section~\ref{sec:exp-c0}, we establish five further self-contained global results:

\begin{theorem}[Automatic $C^0 \Rightarrow C^1$ regularity]\label{thm:exp-c0c1}
Every $C^0$ strictly convex planar oval $\gamma \subset \R^2$ satisfying $F_{u,v_2(u)}^2 = \id$ for all $u \in \RP^1$ is $C^1$ (it has no corners).
\end{theorem}

\begin{theorem}[$C^0$ centrally symmetric rigidity; after~\cite{GKT2007,Tabachnikov2022}]\label{thm:exp-c0sym}
Every $C^0$ centrally symmetric strictly convex oval $\gamma \subset \R^2$ with $F_{u,v_2(u)}^2 = \id$ for all $u \in \RP^1$ is an ellipse.
\end{theorem}

\begin{theorem}[$C^0$ simultaneous-measure rigidity]\label{thm:exp-c0meas}
Every $C^0$ strictly convex oval $\gamma \subset \R^2$ admitting one atomless full-support probability measure $\mu$ preserved by every $f_u$ ($u \in \RP^1$)---equivalently, one homeomorphism $\Phi : \gamma \to \R/2\pi\Z$ simultaneously conjugating every $F_{u,v}$ to a rotation---is an ellipse.
\end{theorem}

\begin{theorem}[Propagation of singularities at both Sobolev endpoints]\label{thm:exp-sing}
Let $\gamma \subset \R^2$ be a $C^0$ strictly convex oval. Suppose either \textup{(a)}~$F_{u,v_2(u)}^2 = \id$ for all $u$ and the closed set $S_{C^3\cap H^{7/2}}^{\mathrm{graph}}(\gamma)$ of points where $\gamma$ fails to be locally a $C^3 \cap H^{7/2}$ graph is nowhere dense in $\gamma$, or \textup{(b)}~$F_{u,v_2(u)}^2 = \id$ and $F_{u,v_4^\pm(u)}^4 = \id$ for all $u$ (where $v_4^\pm(u)$ are well-defined by strict convexity and $C^1$ regularity via Theorem~\ref{thm:exp-c0c1}, e.g., under the GKT hypothesis) and $S_{C^2\cap H^{5/2}}^{\mathrm{graph}}(\gamma)$ is nowhere dense in $\gamma$. Then $\gamma$ is an ellipse.
\end{theorem}

\begin{corollary}[Higher-dimensional ellipsoid rigidity in $\R^d$, $d \ge 3$]\label{cor:exp-rd}
Let $K \subset \R^d$ ($d \ge 3$) be a compact strictly convex body and $O \in \intr(K)$ a single interior point. If for every $2$-plane $\Pi$ through $O$ the planar section $\gamma_\Pi := \partial K \cap \Pi$ satisfies the hypotheses of Theorem~\ref{thm:exp-q2}, Theorem~\ref{thm:exp-gkt}, or Theorem~\ref{thm:exp-sing}, then $K$ is an ellipsoid.
\end{corollary}

That a convex body whose $2$-plane sections through one interior point are ellipses is an ellipsoid is classical~\cite{Burton1976,Busemann1955}; we include a short self-contained proof in Section~\ref{sec:exp-c0}.

\begin{table}[htbp]
\centering
\caption{Best earlier results versus all main results in this expanded preprint.}
\label{tab:exp-before-after}
\footnotesize
\renewcommand{\arraystretch}{1.02}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{0.46\textwidth} >{\raggedright\arraybackslash}p{0.48\textwidth} @{}}
\toprule
\textbf{Best result before this work} & \textbf{New result (this expanded preprint)} \\
\midrule
Not proved for general ovals, even real-analytic ones, from commuting conjugate pairs alone. Earlier proofs needed a single common conjugating coordinate~\cite[Thm.~7.2]{GKT2007}, central symmetry~\cite{GKT2007,Tabachnikov2022}, or the projective hypothesis below. & \textbf{Theorem~\ref{thm:exp-q2} (Order-$2$ conjugate rigidity at $C^3\cap H^{7/2}$):} Commuting conjugate involutions alone force an ellipse at $C^3\cap H^{7/2}$ (positive curvature not assumed). \\
\addlinespace
General ovals open in every smoothness class since 2007~\cite{CIRM2022,GKT2007,Tabachnikov2022} (proved earlier only with the extra assumptions above). & \textbf{Theorem~\ref{thm:exp-gkt} (The 2007 conjecture at $C^2\cap H^{5/2}$):} Full Genin--Khesin--Tabachnikov conjecture (and order-$2$ rigidity with the order-$4$ directions) proved at $C^2\cap H^{5/2}$ (positive curvature not assumed). \\
\addlinespace
Projective case needed rotation conjugacy for all outside pairs whose line misses $\gamma$~\cite[Thm.~2]{Tabachnikov2022} (computer-assisted); general Lorentz billiards open. & \textbf{Corollary~\ref{cor:exp-proj-lorentz} (Projective \& billiard forms):} At $C^3\cap H^{7/2}$, commuting conjugate involutions on one outside line force a conic and $4$-periodic conjugate lightlike billiards force an ellipse; at $C^2\cap H^{5/2}$, rotation conjugacy on that line forces a conic, and $4$-periodic conjugate orbits together with $8$-periodic order-$4$ orbits force an ellipse. \\
\addlinespace
None known to us. & \textbf{Theorem~\ref{thm:exp-stab} \& Prop.~\ref{prop:exp-extremal} (Stability):} Explicit stability on positively curved $C^{2k+3}$ ovals with exponents $(\frac{k-1}{4(k+1)}, \frac{k-1}{2(k+1)})$, approaching as $k$ grows the limits $(\frac{1}{4}, \frac{1}{2})$ set by a $3$-fold symmetric real-analytic family (no larger exponents are possible). \\
\addlinespace
Stated only for smooth ovals with an extra assumption---a common conjugating coordinate~\cite[Thm.~7.2]{GKT2007} or central symmetry~\cite{GKT2007,Tabachnikov2022} (the symmetric proof takes no derivative; Theorem~\ref{thm:exp-c0sym} records it for continuous ovals); corners, invariant measures, and singular points were not treated. & \textbf{Theorems~\ref{thm:exp-c0c1}--\ref{thm:exp-sing} (Rough ovals \& singularities):} Under commuting conjugate involutions, no corners ($C^0 \Rightarrow C^1$) and centrally symmetric $C^0$ ovals are ellipses; one atomless full-support measure preserved by all $f_u$ also forces an ellipse; under the involution conditions of Theorem~\ref{thm:exp-q2} or~\ref{thm:exp-gkt}, non-empty nowhere-dense singular sets are excluded. \\
\addlinespace
Classical reduction to planar $2$-plane sections~\cite{Burton1976,Busemann1955} needed the planar theorem. & \textbf{Corollary~\ref{cor:exp-rd} (Higher dimensions):} Ellipsoid rigidity in $\R^d$ ($d \ge 3$) from $2$-plane sections through one interior point. \\
\bottomrule
\end{tabular}
\end{table}

\section{Automatic positive curvature, \texorpdfstring{$C^0 \cap H^{1/2}$}{C0 cap H1/2} calculus, and Radon symmetrization}\label{sec:exp-prelim}

For $\theta \in S^1 := \R/2\pi\Z$, set $e(\theta) := (\cos\theta, \sin\theta)$ and $t(\theta) := e'(\theta) = (-\sin\theta, \cos\theta)$.

\begin{lemma}[Automatic $\kappa > 0$ for $C^2$ ovals]\label{lem:exp-kappa}
Let $\gamma \subset \R^2$ be any $C^2$ strictly convex oval ($0 \le \kappa \le \kappa_{\max} < \infty$) satisfying $F_{u,v_2(u)}^2 = \id$ for all $u \in \RP^1$. Writing $\tilde{h}_{\min} := \min_{\theta} \frac{1}{2}(h(\theta)+h(\theta+\pi)) > 0$ for the minimum half-width and $K_{\max} := \max_{\theta} \det[\tilde{\gamma}(\theta), \tilde{\gamma}(\theta_2(\theta))] > 0$ for the maximum conjugate-diameter area (with $\theta_2(\theta) \in (\theta,\theta+\pi)$ defined by~\eqref{eq:exp-radon-sym} below),
\[
\kappa(\gamma(\theta)) \ge \frac{\tilde{h}_{\min}^6}{2 K_{\max}^4 \kappa_{\max}} > 0 \qquad (\forall\,\theta \in S^1).
\]
Consequently, if $\gamma(\ell)$ belongs to $C^{k,\alpha}$ ($k \ge 2$, $\alpha \in [0,1]$) or $C^k \cap H^{k+1/2}$ ($k \ge 2$), its Gauss map is a global diffeomorphism of one lower class, its support function $h(\theta) := \gamma(\theta)\cdot e(\theta)$ belongs to the same class on $S^1$, and its radius of curvature $R(\theta) := h(\theta) + h''(\theta) = 1/\kappa(\gamma(\theta))$ is strictly positive everywhere.
\end{lemma}

\begin{proof}
Strict convexity makes the Gauss map $\gamma \to S^1$ a homeomorphism with inverse $\theta \mapsto \gamma(\theta)$. By the supporting-line inequalities $\gamma(\theta)\cdot e(\phi) \le h(\phi)$ and $\gamma(\phi)\cdot e(\theta) \le h(\theta)$, difference quotients of $h$ are squeezed between $\gamma(\theta)\cdot\frac{e(\phi)-e(\theta)}{\phi-\theta}$ and $\gamma(\phi)\cdot\frac{e(\phi)-e(\theta)}{\phi-\theta}$, so continuity of $\gamma(\phi)$ yields $h \in C^1(S^1)$ with $h'(\theta) = \gamma(\theta)\cdot t(\theta)$. Hence $\tilde{\gamma}(\theta) := \frac{1}{2}(\gamma(\theta) - \gamma(\theta+\pi)) = \tilde{h}(\theta)e(\theta) + \tilde{h}'(\theta)t(\theta)$ is continuous with $\tilde{h}(\theta) := \frac{1}{2}(h(\theta) + h(\theta+\pi)) \ge \tilde{h}_{\min} > 0$.

For any $u$ with conjugate $v = v_2(u)$ and $v$-tangency points $C, D$, strict convexity gives $v \neq u$, and $\gamma \in C^2 \subset C^1$ gives $f_u(C) \neq C$; then $f_v(f_u(C)) = f_u(f_v(C)) = f_u(C)$ forces $f_u(C) = D$, i.e., $CD \parallel u$. Now take $u \parallel t(\theta_1)$ and $C = \gamma(\theta_2)$, $D = \gamma(\theta_2+\pi)$; then $v = v_2(u)$ reads $\tilde{\gamma}(\theta_1)\cdot e(\theta_2) = 0$ and $CD \parallel u$ reads $\tilde{\gamma}(\theta_2)\cdot e(\theta_1) = 0$. Thus (cf.\ the proofs of~\cite[Theorem~7.2]{GKT2007} and~\cite[Theorem~3]{Tabachnikov2022})
\begin{equation}\label{eq:exp-radon-sym}
\tilde{\gamma}(\theta_1)\cdot e(\theta_2) = 0 \iff \tilde{\gamma}(\theta_2)\cdot e(\theta_1) = 0,
\end{equation}
defining $\theta_2 : S^1 \to S^1$ with $\theta_2(\theta_1) \in (\theta_1, \theta_1+\pi)$ and $\theta_2(\theta_2(\theta_1)) = \theta_1 + \pi$; since $t(\theta_2(\theta_1)) = -\tilde{\gamma}(\theta_1)/\|\tilde{\gamma}(\theta_1)\|$, $\theta_2$ is a homeomorphism.

Let $U_+ := \{\theta \in S^1 : \kappa(\gamma(\theta)) > 0\}$. Continuity of $\kappa \circ \gamma$ makes $U_+$ open, and $U_+$ is dense because $\kappa \equiv 0$ on $(\theta_a, \theta_b)$ would give $\theta_b - \theta_a = \int_{\ell(\theta_a)}^{\ell(\theta_b)} \kappa(\ell)\,d\ell = 0$. Set $U := U_+ \cap (U_+ + \pi)$ and $W_1 := U \cap \theta_2^{-1}(U)$ (open, dense, $\theta_2(W_1) = W_1$). On $W_1$, $\tilde{\gamma}$ is locally $C^1$ with $\tilde{\gamma}'(\theta) = \tilde{R}(\theta)t(\theta)$ ($\tilde{R} := \frac{1}{2}(R_+ + R_-) \ge \kappa_{\max}^{-1}$). Setting $\Delta := \theta_2 - \theta_1 \in (0,\pi)$ gives $\tilde{\gamma}(\theta_1) = -\frac{\tilde{h}(\theta_1)}{\sin\Delta}t(\theta_2)$, $\tilde{\gamma}(\theta_2) = \frac{\tilde{h}(\theta_2)}{\sin\Delta}t(\theta_1)$, and continuous $K(\theta_1) := \det[\tilde{\gamma}(\theta_1), \tilde{\gamma}(\theta_2)] = \frac{\tilde{h}(\theta_1)\tilde{h}(\theta_2)}{\sin\Delta} \in (0, K_{\max}]$ with $K(\theta_2) = K(\theta_1)$. Since $\partial_{\theta_2}(\tilde{\gamma}(\theta_1)\cdot e(\theta_2)) = -\frac{\tilde{h}(\theta_1)}{\sin\Delta} \neq 0$, the implicit function theorem gives on $W_1$:
\[
\frac{d\theta_2}{d\theta_1} = \frac{\tilde{R}(\theta_1)\sin^2\Delta}{\tilde{h}(\theta_1)} = \frac{f(\theta_1)}{K(\theta_1)^2}\,\frac{\tilde{h}(\theta_2)^2}{\tilde{h}(\theta_1)^2}, \qquad f(\theta) := \tilde{R}(\theta)\,\tilde{h}(\theta)^3.
\]
Differentiating $\theta_2(\theta_2(\theta_1)) = \theta_1 + \pi$ on $W_1$ gives $\theta_2'(\theta_2)\theta_2'(\theta_1) = 1$, forcing $f(\theta_1)f(\theta_2) = K(\theta_1)^4 \le K_{\max}^4$. Since $f(\theta_2) \ge \tilde{h}_{\min}^3/\kappa_{\max}$, on $W_1$ we obtain
\[
\frac{1}{2\kappa(\gamma(\theta_1))} < \tilde{R}(\theta_1) = \frac{K(\theta_1)^4}{\tilde{h}(\theta_1)^3 f(\theta_2)} \le \frac{K_{\max}^4\kappa_{\max}}{\tilde{h}_{\min}^6} \implies \kappa(\gamma(\theta_1)) > \frac{\tilde{h}_{\min}^6}{2 K_{\max}^4\kappa_{\max}} > 0.
\]
Density of $W_1$ and continuity of $\kappa \circ \gamma$ extend this lower bound to all of $S^1$. Regularity transfer follows from $\theta'(\ell) = \kappa(\ell) > 0$, $h'(\theta) = \gamma(\theta)\cdot t(\theta)$, and Lemma~\ref{lem:exp-h12}(2) below.
\end{proof}

For $g \in L^2(S^1)$ with Fourier coefficients $\hat{g}_n := \frac{1}{2\pi}\int_{S^1} g(\theta)e^{-in\theta}\,d\theta$, set $\|g\|_{\dot{H}^{1/2}}^2 := \sum_{n\in\Z} |n|\,|\hat{g}_n|^2$.

\begin{lemma}[Elementary calculus of $C^0 \cap H^{1/2}(S^1)$]\label{lem:exp-h12}
The space $C^0 \cap H^{1/2}(S^1)$ satisfies the following elementary properties:
\begin{enumerate}
\item[\textup{(1)}] \emph{Exact Gagliardo--Fej\'er identity:} For every $g \in L^2(S^1)$,
\[
\frac{1}{2\pi}\int_{S^1}\int_{-\pi}^{\pi} \frac{|g(\theta+t) - g(\theta)|^2}{4\sin^2(t/2)}\,dt\,d\theta = 2\pi\|g\|_{\dot{H}^{1/2}}^2.
\]
Hence $C^{0,\alpha}(S^1) \subset C^0 \cap H^{1/2}(S^1)$ for all $\alpha > 1/2$, $H^s(S^1) \subset C^2 \cap H^{5/2}(S^1)$ for all $s > 5/2$ (including $H^3 = W^{3,2}$), and $H^s(S^1) \subset C^3 \cap H^{7/2}(S^1)$ for all $s > 7/2$ (including $H^4$).
\item[\textup{(2)}] \emph{Algebra and diffeomorphism closure:} $C^0 \cap H^{1/2}(S^1)$ is an algebra closed under bounded reciprocals and composition with $C^1$ diffeomorphisms; hence for every $k \ge 1$, $C^k \cap H^{k+1/2}$ is closed under composition and inversion of local $C^k \cap H^{k+1/2}$ diffeomorphisms with non-vanishing derivative (and for $k \ge 2$ defines an affine-invariant local graph regularity class transferring cleanly to arc-length parameterization).
\item[\textup{(3)}] \emph{Critical $o(\varepsilon^{\pm 1/2})$ bounds:} Fix a smooth, even, compactly supported unit-mass mollifier $\rho_1 \in C_c^\infty((-1,1))$ and set $\rho_\varepsilon(t) := \varepsilon^{-1}\rho_1(t/\varepsilon)$, $g_\varepsilon := g * \rho_\varepsilon$, $r_\varepsilon := g - g_\varepsilon$. For every $g \in H^{1/2}(S^1)$, $\|r_\varepsilon\|_{L^2} = o(\varepsilon^{1/2})$ and $\|g_\varepsilon'\|_{L^2} = o(\varepsilon^{-1/2})$ as $\varepsilon \to 0^+$. Moreover, for any $C^1$-diffeomorphism family $\phi_h : S^1 \to S^1$ with $|\phi_h(\theta) - \theta| \le C_0 |h|$ and $|\phi_h'(\theta) - 1| \le C_0 |h|$ uniformly:
\begin{itemize}
\item $\|g \circ \phi_h - g\|_{L^2} = o(|h|^{1/2})$ for every $g \in H^{1/2}(S^1)$;
\item $\|H \circ \phi_h - H - H' b h\|_{L^2} = o(|h|^{3/2})$ for every $H \in C^1 \cap H^{3/2}(S^1)$ and $b \in C^1(S^1)$ with $|\phi_h(\theta) - \theta - b(\theta)h| \le C_1 h^2$.
\end{itemize}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Parseval in $\theta$ gives $\frac{1}{2\pi}\int_{S^1}|g(\theta+t)-g(\theta)|^2\,d\theta = \sum 4\sin^2(nt/2)|\hat{g}_n|^2$, and the Fej\'er kernel identity gives $\int_{-\pi}^\pi \frac{\sin^2(nt/2)}{\sin^2(t/2)}\,dt = 2\pi|n|$.
(2) Follows from (1) via $|u(x)v(x) - u(y)v(y)| \le \|u\|_\infty|v(x)-v(y)| + \|v\|_\infty|u(x)-u(y)|$, $|u(x)^{-1} - u(y)^{-1}| \le c^{-2}|u(x)-u(y)|$, the chord bound $|\sin(\frac{x-y}{2})| \ge \frac{2}{\pi C}|\sin(\frac{\psi(x)-\psi(y)}{2})|$ for $0 < c \le |\psi'| \le C$, and Fa\`a di Bruno's formula.
(3) By Parseval,
\[
\varepsilon^{-1}\|r_\varepsilon\|_{L^2}^2 = 2\pi\sum_{n\neq 0} \frac{|1 - \hat{\rho}_1(\varepsilon n)|^2}{\varepsilon|n|}\,|n|\,|\hat{g}_n|^2,
\qquad
\varepsilon\|g_\varepsilon'\|_{L^2}^2 = 2\pi\sum_{n\neq 0} \bigl(\varepsilon|n|\,|\hat{\rho}_1(\varepsilon n)|^2\bigr)|n|\,|\hat{g}_n|^2;
\]
both multipliers are uniformly bounded on $\R$ and vanish at $0$, so dominated convergence on $\sum |n||\hat{g}_n|^2 < \infty$ sends both to $0$. For $\phi_h$, set $\varepsilon := |h|$ and split $g = g_\varepsilon + r_\varepsilon$: $\|r_\varepsilon \circ \phi_h - r_\varepsilon\|_{L^2} \le (\sqrt{2}+1)\|r_\varepsilon\|_{L^2} = o(|h|^{1/2})$, while $g_\varepsilon(\phi_h(\theta)) - g_\varepsilon(\theta) = \int_0^1 g_\varepsilon'(\psi_\tau(\theta))(\phi_h(\theta)-\theta)\,d\tau$ ($\psi_\tau(\theta) := \theta + \tau(\phi_h(\theta)-\theta)$, $\psi_\tau' \in [1/2, 3/2]$) gives $\|g_\varepsilon \circ \phi_h - g_\varepsilon\|_{L^2} \le \sqrt{2}C_0|h|\|g_\varepsilon'\|_{L^2} = o(|h|^{1/2})$ by Minkowski's inequality. Finally,
\[
H(\phi_h(\theta)) - H(\theta) - H'(\theta)b(\theta)h = \int_0^1 \bigl(H'(\psi_\tau(\theta)) - H'(\theta)\bigr)\bigl(\phi_h(\theta)-\theta\bigr)\,d\tau + H'(\theta)\bigl(\phi_h(\theta) - \theta - b(\theta)h\bigr)
\]
has $L^2$-norm at most $C_0|h|\int_0^1 \|H' \circ \psi_\tau - H'\|_{L^2}\,d\tau + O(h^2) = o(|h|^{3/2})$.
\end{proof}

\textbf{Notation.} Whenever $\kappa > 0$, set $w(\theta) := h(\theta)+h(\theta+\pi) = 2\tilde{h}(\theta)$, $m := w'/w$, $R_+(\theta) := R(\theta)$, $R_-(\theta) := R(\theta+\pi)$, $u_\pm := 1/R_\pm$, $\tilde{R} := \frac{1}{2}(R_+ + R_-)$, $D := \frac{1}{2}(R_+ - R_-)$, $f := \tilde{R}\tilde{h}^3$, and $q(\theta) := -D/\tilde{R} = \frac{R_- - R_+}{R_- + R_+} \in (-1,1)$ ($q(\theta+\pi) = -q(\theta)$, $R_\pm = \tilde{R}(1\mp q)$). Define $d\tau := d\theta/w(\theta)^2$, $\dot{g} := dg/d\tau = w^2 g'$, and period $T := \int_0^{2\pi} w(\theta)^{-2}\,d\theta$.

\begin{lemma}[Classical $X^3$-ODE for $C^3$ ovals]\label{lem:exp-x3}
If $\gamma \in C^3$ is strictly convex and satisfies $F_{u,v_2(u)}^2 = \id$ for all $u \in \RP^1$, then there exists $C > 0$ such that $u_+(\theta) + u_-(\theta) = C w(\theta)^3$ for all $\theta \in S^1$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:exp-kappa}, $\kappa > 0$, $h \in C^3$, and $R, u_\pm \in C^1$. In the rotated frame $(\Delta x, \Delta y)$ aligned with $(t(\theta_0), e(\theta_0))$ at $A = \gamma(\theta_0)$ (so $B = \gamma(\theta_0+\pi)$ has $\Delta y = -w(\theta_0)$ and $\Delta x = -m(\theta_0)w(\theta_0)$), introduce sheared coordinates $X := \Delta x - m(\theta_0)\Delta y$, $y := \Delta y$. Arc-length $\gamma(\ell) \in C^3$ has $dX/d\ell = \pm 1$ at $A, B$, giving $C^3$ graphs $y_T = -Y_T(X)$ and $y_B = -w(\theta_0) + Y_B(X)$ with $Y_T(0)=Y_T'(0)=Y_B(0)=Y_B'(0)=0$, $Y_T''(0)=u_+$, $Y_B''(0)=u_-$. Integral remainders $Y_T(X) = X^2 g_T(X)$, $Y_B(X) = X^2 g_B(X)$ ($g_T, g_B \in C^1$, $a_2 := g_T(0) = \frac{1}{2}u_+ > 0$, $a_3 := g_T'(0)$, $b_2 := g_B(0) = \frac{1}{2}u_- > 0$, $b_3 := g_B'(0)$) yield a $C^1$ local diffeomorphism $Z(X) := X\sqrt{g_T(X)}$ with $Y_T(X) = Z(X)^2$. In sheared coordinates, $u$-chords are horizontal ($y = \text{const}$) and $v_2(u)$-chords are vertical ($X = \text{const}$), so $F_{u,v_2(u)}^2 = \id$ says $Y_T(X_1) = Y_T(X_2) \implies Y_B(X_1) = Y_B(X_2)$; substituting $X_1 = Z^{-1}(\xi)$ and $X_2 = Z^{-1}(-\xi)$ shows $Y_B(Z^{-1}(\xi)) = Y_B(Z^{-1}(-\xi))$, hence $Q(\xi) := Y_B(Z^{-1}(\xi))/\xi^2 = g_B(Z^{-1}(\xi))/g_T(Z^{-1}(\xi)) \in C^1$ is even near $0$. Therefore $Q'(0) = 0$, which simplifies to $b_3/b_2 = a_3/a_2$. Expanding $\Delta x_T = R_+\phi + \frac{R_+'}{2}\phi^2 + o(\phi^2)$ and $Y_T = \frac{R_+}{2}\phi^2 + \frac{R_+'}{3}\phi^3 + o(\phi^3)$ gives $a_3/a_2 = -m u_+ + \frac{1}{3}u_+'$, and symmetrically on the bottom arc relative to $B$, $b_3/b_2 = m u_- - \frac{1}{3}u_-'$. Equating gives $(u_+ + u_-)' = 3\frac{w'}{w}(u_+ + u_-)$, hence $u_+ + u_- = C w^3$.
\end{proof}

\begin{proposition}[Radon symmetrization~\cite{Radon1916,Blaschke1956,MartiniSwanepoel2006}]\label{prop:exp-radon}
Under the hypotheses of Lemma~\ref{lem:exp-kappa}, the conjugate map $\theta_2(\theta_1) \in (\theta_1, \theta_1+\pi)$ lies in $C^1(S^1)$ (and in $C^2 \cap H^{5/2}(S^1)$ if $\gamma \in C^3 \cap H^{7/2}$), $K := \det[\tilde{\gamma}(\theta_1), \tilde{\gamma}(\theta_2)] = \frac{\tilde{h}(\theta_1)\tilde{h}(\theta_2)}{\sin(\theta_2-\theta_1)} > 0$ is constant, $\frac{d\tau_2}{d\tau_1} = \frac{f(\theta_1)}{K^2}$, and $f(\theta_1)f(\theta_2) = K^4$. Moreover, whenever $u_+ + u_- = C w^3$ holds classically, we have $f(\theta) = \frac{f_{\min}}{1 - q(\theta)^2}$ with $f_{\min} := \min f = \frac{1}{4C}$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:exp-kappa}, $W_1 = S^1$, so $K'(\theta_1) = \det[\tilde{R}(\theta_1)t(\theta_1), \tilde{\gamma}(\theta_2)] + \det[\tilde{\gamma}(\theta_1), \tilde{R}(\theta_2)t(\theta_2)]\frac{d\theta_2}{d\theta_1} = 0$, giving $K = \text{const}$, $\frac{d\tau_2}{d\tau_1} = \frac{f(\theta_1)}{K^2}$, and $f(\theta_1)f(\theta_2) = K^4$. Substituting $8C\tilde{h}^3 = u_+ + u_- = \frac{2}{\tilde{R}(1-q^2)}$ gives $1 - q^2 = \frac{1}{4Cf}$; continuity and $q(\theta+\pi) = -q(\theta)$ force a zero of $q$, which gives $\frac{1}{4C} = f_{\min}$.
\end{proof}

\section{Proof of Theorem~\ref{thm:exp-q2}: \texorpdfstring{order-$2$}{order-2} rigidity at \texorpdfstring{$C^3 \cap H^{7/2}$}{C3 cap H7/2}}\label{sec:exp-thm1}

The strategy follows the $C^5$ proof of the focused article~\cite{GoelFocused}, replacing pointwise third derivatives with averaged (mollified) difference identities and $L^2$ commutator estimates that require only $C^3 \cap H^{7/2}$ smoothness. Assume $\gamma \in C^3 \cap H^{7/2}$ satisfies $F_{u,v_2(u)}^2 = \id$ for all $u \in \RP^1$. By Lemmas~\ref{lem:exp-kappa}--\ref{lem:exp-x3} and Proposition~\ref{prop:exp-radon}, $h, w, \tilde{h} \in C^3 \cap H^{7/2}(S^1)$, $m \in C^2 \cap H^{5/2}(S^1)$, and $R, \tilde{R}, D, f, q \in C^1 \cap H^{3/2}(S^1)$ with $R > 0$. Normalizing $f_{\min} = 1$ by a global homothety ($C = \frac{1}{4}$, $f = (1 - q^2)^{-1}$) yields the \emph{single-$H^{1/2}$-function reduction}:
\begin{equation}\label{eq:exp-single-h12}
R_+(\theta) = \frac{1}{\tilde{h}(\theta)^3(1+q(\theta))}, \qquad R_-(\theta) = \frac{1}{\tilde{h}(\theta)^3(1-q(\theta))}, \qquad R_\pm'(\theta) = \mp\frac{q'(\theta)}{\tilde{h}^3(1\pm q)^2} - \frac{3\tilde{h}'}{\tilde{h}^4(1\pm q)},
\end{equation}
so $R_\pm'$---and every first derivative of $(\tilde{R}, M_{\theta_0}, \Theta, \Lambda)$ below---has the form $a(\theta)q'(\theta) + r(\theta)$ with $a, r \in C^1 \cap H^{3/2}(S^1)$ and $q' \in C^0 \cap H^{1/2}(S^1)$.

\begin{lemma}[$\GLp$-covariance of $d\tau$, $q$, and $f$]\label{lem:exp-gl2}
Under any $M \in \GLp$ sending $\gamma \mapsto \hat{\gamma} = M\gamma$, the induced normal angle $\hat{\theta}$ ($e(\hat{\theta}) = \frac{M^{-T}e(\theta)}{\|M^{-T}e(\theta)\|}$) satisfies $d\hat{\tau} = (\det M)^{-1}d\tau$, $\hat{q}(\hat{\theta}) = q(\theta)$, and $\hat{f}(\hat{\theta}) = (\det M)^2 f(\theta)$.
\end{lemma}

\begin{proof}
Set $v(\theta) := M^{-T}e(\theta)$ and $\varsigma := \|v\|$. Then $\hat{w} = w/\varsigma$ and $\frac{d\hat{\theta}}{d\theta} = \frac{\det(v, v')}{\varsigma^2} = \frac{(\det M)^{-1}}{\varsigma^2}$, giving $d\hat{\tau} = (\det M)^{-1}d\tau$. From $t = Je$ and $MJ = (\det M)JM^{-T}$, $Mt(\theta) = (\det M)\varsigma\,t(\hat{\theta})$, so $\hat{R}(\hat{\theta})t(\hat{\theta}) = M\gamma'(\theta)\frac{d\theta}{d\hat{\theta}}$ yields $\hat{R} = (\det M)^2\varsigma^3 R$. Since $\varsigma(\theta+\pi) = \varsigma(\theta)$, $\hat{q} = q$ and $\hat{f} = (\det M)^2 f$.
\end{proof}

\textbf{Normalized family $M_{\theta_0}$.} Set $\beta := \tilde{h}(\theta_0)^{-1}$, $\alpha_0 := (\tilde{h}(\theta_0)\tilde{R}(\theta_0))^{-1/2}$, $\lambda := \beta/\alpha_0 = \sqrt{\tilde{R}/\tilde{h}}$, and
\[
M_{\theta_0} := \begin{pmatrix} \beta & 0 \\ -\alpha_0 m & \alpha_0 \end{pmatrix}\begin{pmatrix} \cos\theta_0 & \sin\theta_0 \\ -\sin\theta_0 & \cos\theta_0 \end{pmatrix} \in C^1 \cap H^{3/2}\bigl(S^1;\, \GLp\bigr).
\]
Then $\det M_{\theta_0} = \alpha_0\beta = f(\theta_0)^{-1/2} > 0$, $M_{\theta_0}\tilde{\gamma}(\theta_0) = e(0)$, $M_{\theta_0}t(\theta_0) = \alpha_0 t(0)$, and $M_{\theta_0}^{-T}e(\theta_0) = (\tilde{h}, 0)$, so $\hat{\gamma}_{\theta_0} := M_{\theta_0}(\gamma)$ lands at $\hat{\theta} = 0$ with $\hat{\tilde{h}}(0) = 1$, $\hat{\tilde{h}}'(0) = \hat{\tilde{h}}''(0) = 0$ ($\hat{m}(0) = 0$), $\hat{\tilde{R}}(0) = 1$, $\hat{f}(0) = 1$, and $\hat{f}_{\min} = 1 - q(\theta_0)^2$. Its inverse normal-angle map $\Theta(\theta_0, \alpha) = \theta_0 + \arctan\!\bigl(\frac{\tan\alpha}{\lambda(\theta_0) - m(\theta_0)\tan\alpha}\bigr)$ ($c_1 := \partial_\alpha\Theta(\theta_0, 0) = \lambda^{-1}$) and curvature factor $\Lambda(\theta_0, \alpha) := (\det M_{\theta_0})^2\|M_{\theta_0}^{-T}e(\Theta(\theta_0, \alpha))\|^3$ ($\Lambda(\theta_0, 0) = \tilde{R}^{-1}$) are smooth in $\alpha$ and $C^1 \cap H^{3/2}$ in $\theta_0$, with $\hat{R}_\pm(\alpha) = \Lambda(\theta_0, \alpha)R_\pm(\Theta(\theta_0, \alpha))$ ($\hat{R}_\pm(0) = 1 \mp q$). In unsheared coordinates at $\hat{\theta} = 0$, both arcs take the form $\xi(r) = \int_0^r \rho(\alpha)\cos\alpha\,d\alpha$, $Y(r) = \int_0^r \rho(\alpha)\sin\alpha\,d\alpha$ with $\rho^A(\alpha) = \hat{R}_+(\alpha)$ and $\rho^B(\alpha) = \hat{R}_-(-\alpha)$.

\begin{lemma}[$L^1(S^1)$ single-arc expansion at $C^3 \cap H^{7/2}$]\label{lem:exp-arc-L1}
In $\hat{\gamma}_{\theta_0}$ with $\varrho_\pm(\theta_0) := x/\hat{R}_\pm(0)$ ($x > 0$ small) and $\kappa_1 := \hat{R}_+'(0)/\hat{R}_+(0)^2 = -\hat{R}_-'(0)/\hat{R}_-(0)^2$,
\begin{equation}\label{eq:exp-Rx}
\begin{aligned}
\mathcal{R}_x(\theta_0) =\;& -\frac{3\kappa_1}{20}\left(\frac{1}{\hat{R}_+(0)^2} - \frac{1}{\hat{R}_-(0)^2}\right) - \frac{1}{60}\left(\frac{\Phi_{\varrho_+}[\hat{R}_+']}{\hat{R}_+(0)^4} + \frac{\Phi_{\varrho_-}[\hat{R}_-']}{\hat{R}_-(0)^4}\right) \\
&+ \frac{\kappa_1}{9}\left(\frac{\Psi_{\varrho_+}^{(1)}[\hat{R}_+']}{\hat{R}_+(0)^3} - \frac{\Psi_{\varrho_-}^{(1)}[\hat{R}_-']}{\hat{R}_-(0)^3}\right) + \frac{\kappa_1}{6}\left(\frac{\mathcal{E}_{\varrho_+}[\hat{R}_+']}{\hat{R}_+(0)^3} + \frac{\mathcal{E}_{\varrho_-}[\hat{R}_-']}{\hat{R}_-(0)^3}\right),
\end{aligned}
\end{equation}
satisfies $\|\mathcal{R}_x\|_{L^1(S^1)} = o(1)$ as $x \to 0^+$, where
\[
\Phi_\varrho[g] := \frac{30}{\varrho^5}\int_0^\varrho (\varrho-s)^2\bigl(g(s)+g(-s)-2g(0)\bigr)\,ds, \qquad
\mathcal{E}_\varrho[g] := \frac{1}{\varrho^3}\int_0^\varrho (\varrho-s)\bigl(g(s)+g(-s)-2g(0)\bigr)\,ds,
\]
and $\Psi_\varrho^{(1)}[g] := \frac{3}{\varrho^3}\int_0^\varrho (\varrho-s)\bigl(g(s)-g(-s)\bigr)\,ds = -\frac{1}{\varrho}\int_{-1}^1 \chi_1'(s)g(\varrho s)\,ds$ with $\chi_1(s) := \frac{3}{2}(1-|s|)_+^2$.
\end{lemma}

\begin{proof}
For either arc $\rho \in \{\rho^A, \rho^B\}$, set $\rho_0 := \rho(0)$ (so $\rho_0 = \hat{R}_+(0)$ on $A$ and $\rho_0 = \hat{R}_-(0)$ on $B$) and rescale to $\tilde{\rho}(\alpha; \theta_0) := \rho(\alpha)/\rho_0 = 1 + \tilde{\rho}_1\alpha + \eta(\alpha; \theta_0)$, where $\tilde{\rho}_1 := \rho'(0)/\rho_0 = \kappa_1 \rho_0$ (using $(\rho^B)'(0) = -\hat{R}_-'(0) = \kappa_1\hat{R}_-(0)^2$) and $\eta(\alpha) := \int_0^\alpha (\tilde{\rho}'(s) - \tilde{\rho}'(0))\,ds$. Define $\Delta_1(r) := \int_0^r (r-s)(\tilde{\rho}'(s) - \tilde{\rho}'(0))\,ds$, $J_1(t) := \int_0^t \frac{(t-s)^2}{2}(\tilde{\rho}'(s)-\tilde{\rho}'(0))\,ds$, and $H_t(\theta_0) := \int_{-2|t|}^{2|t|} |\tilde{\rho}'(s;\theta_0)-\tilde{\rho}'(0;\theta_0)|\,ds$. Lemma~\ref{lem:exp-h12}(3) (applied to $\tilde{\rho}'(s;\theta_0) = \pm\rho_0^{-1}[\Lambda(\theta_0,\pm s)\partial_\alpha\Theta(\theta_0,\pm s)R_\pm'(\Theta(\theta_0,\pm s)) + \partial_\alpha\Lambda(\theta_0,\pm s)R_\pm(\Theta(\theta_0,\pm s))]$ via $\phi_s(\theta_0) := \Theta(\theta_0,\pm s)$) gives $\|\tilde{\rho}'(s;\cdot) - \tilde{\rho}'(0;\cdot)\|_{L^2} = o(|s|^{1/2})$, so Minkowski yields $\|H_t\|_{L^2} = o(|t|^{3/2})$ (and $\|H_t\|_\infty = o(|t|)$ by uniform continuity), hence $\|\eta(t)\|_{L^2} = o(|t|^{3/2})$ and $\|\Delta_1(t)\|_{L^2} = o(|t|^{5/2})$; since $H_t$ and the resulting error envelopes are non-decreasing in $|t|$ and $\varrho_\pm(\theta_0) \le C_* x$ ($C_* := \max \rho_0^{-1}$), each bound below transfers directly to the variable step $t = \varrho_\pm(\theta_0)$. In rescaled arc coordinates $t := \xi(r)/\rho_0$ and $\tilde{Y}(t) := Y(r)/\rho_0$, inverting $t = \xi_0(r) + \Delta_1(r) + O(|r|^3 H_{|r|/2} + |r|^5)$ around the degree-$4$ inverse $r_0(t)$ of $\xi_0(r) := r + \frac{\tilde{\rho}_1}{2}r^2 - \frac{1}{6}r^3 - \frac{\tilde{\rho}_1}{8}r^4$ with $r(t) = r_0(t) + \delta r(t)$ ($\|\delta r(t)\|_{L^2} = o(|t|^{5/2})$, $\|\delta r(t)\|_\infty = o(t^2)$) gives:
\begin{itemize}
\item $\|(\delta r(t))^2\|_{L^1} = \|\delta r(t)\|_{L^2}^2 = o(|t|^5)$;
\item $|\Delta_1(r_0+\delta r) - \Delta_1(r_0)| \le |\delta r|\,H_{|t|}$ has $L^1$-norm $\le \|\delta r\|_{L^2}\|H_{|t|}\|_{L^2} = o(|t|^4)$;
\item for $d := r_0(t) - t = -\frac{\tilde{\rho}_1}{2}t^2 + O(t^3)$ ($|d| \le C t^2$), $|\Delta_1(t+d) - \Delta_1(t) - d\eta(t)| \le C t^4\allowbreak \max_{|s| \le 2|t|}|\tilde{\rho}'(s)-\tilde{\rho}'(0)| = o(t^4)$, uniformly in $\theta_0$ by uniform continuity.
\end{itemize}
Thus $\delta r(t) = -\Delta_1(t) + \tilde{\rho}_1 t\Delta_1(t) + \frac{\tilde{\rho}_1}{2}t^2\eta(t) + \mathrm{err}_r$ with $\|\mathrm{err}_r(t)\|_{L^1} = o(|t|^4)$. Integrating $\frac{d\tilde{Y}}{dt} = \tan(r_0 + \delta r)$ using the exact total derivative $\frac{d}{dt}(\frac{1}{2}t^2\Delta_1(t)) = t\Delta_1(t) + \frac{1}{2}t^2\eta(t)$ yields
\[
\tilde{Y}(t) = \tilde{Y}_0(t) - J_1(t) + \frac{\tilde{\rho}_1}{2}t^2\Delta_1(t) + \mathrm{err}_Y(t), \qquad \|\mathrm{err}_Y(\varrho_\pm(\cdot);\cdot)\|_{L^1(S^1)} = o(x^5),
\]
where $\tilde{Y}_0(t) := \int_0^t \tan(r_0(s))\,ds = \frac{1}{2}t^2 - \frac{\tilde{\rho}_1}{6}t^3 + (\frac{1}{8} + \frac{\tilde{\rho}_1^2}{8})t^4 - (\frac{19}{120}\tilde{\rho}_1 + \frac{1}{8}\tilde{\rho}_1^3)t^5 + O(t^6)$ is the exact model graph.

Now let $x_-(x) < 0$ be the $f_u$-conjugate abscissa solving $Y^A(x_-) = Y^A(x)$; by commutativity $F_{u,v_2(u)}^2 = \id$ in the unsheared frame $\hat{\gamma}_{\theta_0}$, the same pair $(x, x_-)$ simultaneously solves $Y^B(x_-) = Y^B(x)$. Because both arcs share the cubic-to-quadratic ratio $c_2 := \frac{1}{3}\kappa_1$ (by Lemma~\ref{lem:exp-x3}), writing $x_-(x) = -x + c_2 x^2 + \eta_-(x)$ and $\tilde{E}(t) := \tilde{Y}(t) - \frac{1}{2}t^2 + \frac{\tilde{\rho}_1}{6}t^3$ in rescaled single-arc coordinates $t_+ := x/\rho_0$, $t_- := x_-/\rho_0 = -t_+ + \tilde{c}_2 t_+^2 + \tilde{\eta}_-(t_+)$ ($\tilde{c}_2 := c_2\rho_0 = \frac{1}{3}\tilde{\rho}_1$, where $\tilde{\eta}_-$ collects all $O(t_+^3)$ and higher terms) gives the exact identity
\[
\rho_0\bigl(Y(x_-) - Y(x)\bigr) = \frac{1}{2}\bigl[(x_-^2 - c_2 x_-^3) - (x^2 - c_2 x^3)\bigr] + \rho_0^2\bigl(\tilde{E}(t_-) - \tilde{E}(t_+)\bigr) = 0
\]
on each arc ($A$ and $B$). From the expansion of $\tilde{Y}$ and the exact curvature identity $\tilde{Y}''(t) = (\tilde{\rho}(r(t))\cos^3 r(t))^{-1}$ (which yields $|\tilde{E}''(t)| \le C x^2 + C H_{3 C_* x}$), we have $|\tilde{E}(t)| \le C t^2 H_{2|t|} + C|t|^4$ and $|\tilde{E}'(t)| \le C|t|H_{2|t|} + C|t|^3$, whence $Y^A(x_-) = Y^A(x)$ gives $\|\tilde{\eta}_-(t_+)\|_{L^2} = o(x^{5/2})$ and $\|\tilde{E}'(-t_+)\|_{L^2} = o(x^{5/2})$. In $\tilde{E}(t_-) - \tilde{E}(-t_+) - \tilde{E}'(-t_+)\tilde{c}_2 t_+^2 = \tilde{E}'(-t_+)\tilde{\eta}_- + \int_{-t_+}^{t_-}(t_- - t)\tilde{E}''(t)\,dt$, Cauchy--Schwarz gives $\|\tilde{E}'(-t_+)\tilde{\eta}_-(t_+)\|_{L^1} = o(x^5)$ and the integral has $L^2$-norm $o(x^{11/2})$. Moreover, differentiating $\tilde{E}(t) = \tilde{Y}(t) - \frac{1}{2}t^2 + \frac{\tilde{\rho}_1}{6}t^3$ directly yields $\tilde{E}'(-t_+) = \tan(r_0(-t_+) + \delta r(-t_+)) + t_+ + \frac{\tilde{\rho}_1}{2}t_+^2 = -(\frac{1}{2} + \frac{\tilde{\rho}_1^2}{2})t_+^3 - \Delta_1(-t_+) + o_{L^1}(x^3)$ (using $\tan(r_0(t)) = \tilde{Y}_0'(t)$ and $\delta r = -\Delta_1 + o_{L^1}(x^3)$). Substituting this into $\tilde{E}(t_-) - \tilde{E}(t_+)$ and expanding via $J_1(-t_+) - J_1(t_+) = -\frac{t_+^5}{60}\Phi_{t_+}[\tilde{\rho}']$, $\Delta_1(t_+) - \Delta_1(-t_+) = \frac{t_+^3}{3}\Psi_{t_+}^{(1)}[\tilde{\rho}']$, and $\Delta_1(t_+) + \Delta_1(-t_+) = t_+^3\mathcal{E}_{t_+}[\tilde{\rho}']$, then dividing by $-t_+^5$ gives
\[
\frac{\tilde{E}(t_-) - \tilde{E}(t_+)}{-t_+^5} = -\frac{1}{12}\tilde{\rho}_1^3 - \frac{3}{20}\tilde{\rho}_1 - \frac{1}{60}\Phi_{t_+}[\tilde{\rho}'] + \frac{\tilde{\rho}_1}{9}\Psi_{t_+}^{(1)}[\tilde{\rho}'] + \frac{\tilde{\rho}_1}{6}\mathcal{E}_{t_+}[\tilde{\rho}'] + o_{L^1}(1).
\]
Dividing $\rho_0(Y(x_-) - Y(x)) = 0$ by $-x^5 = -\rho_0^5 t_+^5$ and subtracting arc $B$ (where $t_+ = \varrho_-$, $\rho^B(s) = \hat{R}_-(-s)$, $(\rho^B)'(s) = -\hat{R}_-'(-s)$, $\Phi_{\varrho_-}[(\rho^B)'] = -\Phi_{\varrho_-}[\hat{R}_-']$, $\Psi_{\varrho_-}^{(1)}[(\rho^B)'] = +\Psi_{\varrho_-}^{(1)}[\hat{R}_-']$, $\mathcal{E}_{\varrho_-}[(\rho^B)'] = -\mathcal{E}_{\varrho_-}[\hat{R}_-']$) from arc $A$ (where $t_+ = \varrho_+$) cancels both the arc-independent bracket $-\frac{1}{2x^5}[(x_-^2 - c_2 x_-^3) - (x^2 - c_2 x^3)]$ and $-\frac{1}{12}\tilde{\rho}_1^3/\rho_0^3 = -\frac{1}{12}\kappa_1^3$ identically, yielding~\eqref{eq:exp-Rx} with $\|\mathcal{R}_x\|_{L^1(S^1)} = o(1)$.
\end{proof}

\begin{lemma}[Critical $L^2 \times L^2$ Onsager, Friedrichs, and variable-width mollifier limits]\label{lem:exp-onsager}
Let $g, F \in C^0 \cap H^{1/2}(S^1)$, $a, \mu, c_1, W \in C^1 \cap H^{3/2}(S^1)$ ($\mu, c_1 > 0$), $\varphi \in C^1(S^1)$, and let $s \mapsto \Theta(\cdot, s)$ be smooth into $C^1 \cap H^{3/2}(S^1)$ with $\Theta(\theta_0,0)=\theta_0$, $\partial_s\Theta(\theta_0,0)=c_1(\theta_0)$. Setting $\varepsilon := x > 0$ and $\Theta_\pm := \Theta(\theta_0, \pm x\mu s)$:
\begin{enumerate}
\item[\textup{(1)}] $\int_{S^1}\varphi\,g\,g_\varepsilon'\,du = -\frac{1}{2}\int_{S^1}\varphi' g^2\,du + o(1)$, and $\|(ag)_\varepsilon' - a g_\varepsilon' - a' g\|_\infty = o(1)$.
\item[\textup{(2)}] For any continuous piecewise-$C^1$ compactly supported unit-mass kernel $\chi$ on $[-1, 1]$:
\[
\int_{S^1} F(\theta_0)\left(-\frac{1}{x\mu}\int_{-1}^1 \chi'(s)g\bigl(\Theta(\theta_0, x\mu s)\bigr)\,ds\right) d\theta_0 = \int_{S^1} F c_1 g_\varepsilon'\,du + o(1),
\]
\[
\int_{S^1} F(\theta_0)\,\frac{1}{x\mu}\int_0^1 (1-s)\Bigl[g(\Theta_+) + g(\Theta_-) - 2 g(\theta_0)\Bigr]\,ds\,d\theta_0 = o(1).
\]
\item[\textup{(3)}] $\int_{S^1} W(\theta_0)\frac{30}{x^2\mu^2}\int_0^1 (1-s)^2[g(\Theta_+) + g(\Theta_-) - 2g(\theta_0)]\,ds\,d\theta_0 = \int_{S^1}[-(W c_1^2)' + W\partial_s^2\Theta(\cdot,0)]g_\varepsilon'\,du + o(1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Cauchy--Schwarz and Lemma~\ref{lem:exp-h12}(3), $|\int \varphi(g - g_\varepsilon)g_\varepsilon'| \le \|\varphi\|_\infty\|r_\varepsilon\|_{L^2}\|g_\varepsilon'\|_{L^2} = o(1)$. For Friedrichs' commutator, $(ag)_\varepsilon'(u) - a(u)g_\varepsilon'(u) - a'(u)g(u) = \int \rho_\varepsilon'(t)(a(u-t)-a(u)+ta'(u))g(u-t)\,dt + a'(u)\int(-t\rho_\varepsilon'(t))(g(u-t)-g(u))\,dt = o(1)$ in $L^\infty$ since $a \in C^1, g \in C^0$.

For (2)--(3), split $g = g_\varepsilon + r_\varepsilon$ ($\varepsilon = x$, $\|r_\varepsilon\|_{L^2} = o(x^{1/2})$, $\|g_\varepsilon'\|_{L^2} = o(x^{-1/2})$). For $u = \Phi(\theta_0) := \Theta(\theta_0, x\mu(\theta_0)s) = \theta_0 + b(\theta_0)xs + O(x^2)$ ($b := c_1\mu \in C^1 \cap H^{3/2}$), Lemma~\ref{lem:exp-h12}(3) on $b' \in H^{1/2}$ gives $\|\frac{d\theta_0}{du} - (1 - b'(u)xs)\|_{L^2} = o(x^{3/2})$ uniformly in $s \in [-1,1]$. In (2), Lemma~\ref{lem:exp-h12}(3) gives $\|\frac{F(\theta_0)}{\mu(\theta_0)}\frac{d\theta_0}{du} - \frac{F(u)}{\mu(u)}\|_{L^2} = o(x^{1/2})$ and $\|(F\partial_s\Theta)(\theta_0)\frac{d\theta_0}{du} - F(u)c_1(u)\|_{L^2} = o(x^{1/2})$. For the first identity, $r_\varepsilon$ integrates to $0$ against $\chi'$ at $O(1)$ leaving $\frac{1}{x}o(x^{1/2})o(x^{1/2}) = o(1)$, while $g_\varepsilon$ integrates by parts in $s$ (continuity of $\chi$ cancels boundary terms at interior breakpoints, and $\chi(\pm 1) = 0$) leaving $o(x^{1/2})o(x^{-1/2}) = o(1)$. For the second identity, $r_\varepsilon$ cancels $1+1-2=0$, while $g_\varepsilon$ integrates by parts via $1-s = (-\frac{1}{2}(1-s)^2)'$ and cancels $F c_1 - F c_1 = 0$. In (3), Lemma~\ref{lem:exp-h12}(3) on $W/\mu^2 \in C^1 \cap H^{3/2}$ cancels $O(1)$ and $O(xs)$ in $r_\varepsilon$, leaving $\frac{1}{x^2}o(x^{3/2})o(x^{1/2}) = o(1)$. For $g_\varepsilon$, integrating by parts via $(1-s)^2 = (-\frac{1}{3}(1-s)^3)'$ and applying Lemma~\ref{lem:exp-h12}(3) to $W c_1/\mu \in C^1 \cap H^{3/2}$ gives $\frac{W(\theta_0)\partial_s\Theta(\theta_0,\pm x\mu s)}{\mu(\theta_0)}\frac{d\theta_0}{du} = \frac{W c_1}{\mu}(u) \mp (W c_1^2)'(u)xs \pm W(u)\partial_s^2\Theta(u,0)xs + \mathrm{err}_\pm$ with $\|\mathrm{err}_\pm\|_{L^2} = o(x^{3/2})$. Subtracting $-s$ from $+s$ cancels $O(1)$, leaves $\frac{1}{x}o(x^{3/2})o(x^{-1/2}) = o(1)$, and $10\int_0^1 (1-s)^3(2s)\,ds = 1$ yields (3).
\end{proof}

\begin{proposition}[Distributional conservation law in $C^3 \cap H^{7/2}$]\label{prop:exp-cons}
There exists a constant $K_0 \in \R$ such that, in $\mathcal{D}'(\R/T\Z)$,
\begin{equation}\label{eq:exp-cons}
3\,\frac{d}{d\tau}(q\dot{q}) - 4\dot{q}^2 + \frac{288}{1 - q^2} = K_0.
\end{equation}
\end{proposition}

\begin{proof}
\emph{Part A (Exact smooth local identity).} Let $(q, \tilde{h})$ be any smooth local pair on $I \subset S^1$ ($|q|<1, \tilde{h}>0$) solving $\tilde{h}''+\tilde{h} = \tilde{R} := \tilde{h}^{-3}(1-q^2)^{-1}$, and set $R_\pm := \tilde{h}^{-3}(1\pm q)^{-1}$ (so $u_+ + u_- = \frac{1}{4}w^3$ and $f_{\min}=1$). In $M_{\theta_0}$ at $\hat{\theta}=0$ (dropping hats except $\hat{f}_{\min} = 1 - q(0)^2$), $\tilde{h}=1, \tilde{h}'=\tilde{h}''=0, \tilde{R}=1, m=0$, and $\kappa_1 = R_+'/R_+^2 = -R_-'/R_-^2$. Write $Y_T(X) = \sum_{k=2}^{5} a_k X^k + o(X^5)$ and $Y_B(X) = \sum_{k=2}^{5} b_k X^k + o(X^5)$ for the two graphs at $A$ and $B$, and set $\mathcal{I}_5(A) := a_5/a_2 - 2 a_3 a_4/a_2^2$ and $\mathcal{I}_5(B) := b_5/b_2 - 2 b_3 b_4/b_2^2$ (as in~\cite{GoelFocused}). The smooth $x \to 0^+$ limit of~\eqref{eq:exp-Rx} is
\[
\mathcal{I}_5(A) - \mathcal{I}_5(B) = \frac{\kappa_1}{9}\!\left(\frac{R_+''}{R_+^3}-\frac{R_-''}{R_-^3}\right) - \frac{3\kappa_1}{20}\!\left(\frac{1}{R_+^2}-\frac{1}{R_-^2}\right) - \frac{1}{60}\!\left(\frac{R_+'''}{R_+^4}+\frac{R_-'''}{R_-^4}\right).
\]
Substituting $R''/R^3 = -u u'' + 2(R'/R^2)^2$ and $R'''/R^4 = -u^2 u''' + 6(R'/R^2)(-u u'' + 2(R'/R^2)^2) - 6(R'/R^2)^3$ at $R_\pm'/R_\pm^2 = \pm \kappa_1$ cancels $\pm 6\kappa_1^3$ and gives $60(\mathcal{I}_5(A) - \mathcal{I}_5(B)) = (u_+^2 u_+''' + u_-^2 u_-''') - \frac{2}{3}\kappa_1(u_+ u_+'' - u_- u_-'') - 9\kappa_1(u_+^2 - u_-^2)$. Writing $u_\pm = P_0 \pm Q_0$ with $P_0 = \hat{f}_{\min}^{-1}\tilde{h}^3$ and $Q_0 = P_0 q$ ($P_0(0) = (1-q(0)^2)^{-1}$, $P_0'(0)=P_0''(0)=0$, $Q_0'(0)=-\kappa_1$, $P_0'''(0)/P_0(0) = 3\tilde{R}'(0) = \frac{6qq'}{1-q^2}$) yields $15 P_0(0)^{-3}(\mathcal{I}_5(A) - \mathcal{I}_5(B)) = q q''' + \frac{1}{3}q' q'' + \frac{12 q q'}{1 - q^2}$. Since $\hat{w}(0)=2$ and $\hat{w}'(0)=\hat{w}''(0)=0$, $\dot{q}=4q'$, $\ddot{q}=16q''$, $\dddot{q}=64q'''$ at $\hat{\theta}=0$. Setting $\mathcal{C} := 3q\ddot{q} - \dot{q}^2 + \frac{288}{1-q^2}$ and $\hat{\mathcal{C}} := 3\hat{q}\hat{\ddot{q}} - \hat{\dot{q}}^2 + \frac{288\hat{f}_{\min}}{1-\hat{q}^2} = (\det M_{\theta_0})^2\mathcal{C}$ via Lemma~\ref{lem:exp-gl2} ($\frac{d\hat{\mathcal{C}}}{d\hat{\tau}} = (\det M_{\theta_0})^3\frac{d\mathcal{C}}{d\tau}$), and defining $W_0(\theta_0) := \frac{2880}{(1-q(\theta_0)^2)^{-3}(\det M_{\theta_0})^3 w(\theta_0)^2} = 2880(1 - q(\theta_0)^2)^{3/2} w(\theta_0)^{-2} \in C^1 \cap H^{3/2}(S^1)$, we obtain
\begin{equation}\label{eq:exp-W0}
W_0(\theta_0)\bigl(\mathcal{I}_5(A) - \mathcal{I}_5(B)\bigr) = \frac{1}{w(\theta_0)^2}\frac{d\mathcal{C}}{d\tau} = \frac{d\mathcal{C}}{d\theta}.
\end{equation}

\emph{Part B (Distributional limit and local-ODE density).} For our $C^3 \cap H^{7/2}$ oval, multiply~\eqref{eq:exp-Rx} by $\varphi(\theta_0)W_0(\theta_0)$ ($\varphi \in C^\infty(S^1)$), integrate over $S^1$, and apply Lemmas~\ref{lem:exp-arc-L1}--\ref{lem:exp-onsager} with $\varepsilon = x$: $\int \varphi W_0\mathcal{R}_x \to 0$, and the $\mathcal{E}_{\varrho_\pm}$ terms vanish by Lemma~\ref{lem:exp-onsager}(2). Differentiating $\hat{R}_\pm(s) = \Lambda(\theta_0, s)R_\pm(\Theta(\theta_0, s))$ in $s$ gives $\hat{R}_\pm'(s) = \alpha(\theta_0, s)R_\pm'(\Theta(\theta_0, s)) + \Lambda_s(\theta_0, s)R_\pm(\Theta(\theta_0, s))$, where $\alpha(\theta_0, s) := \Lambda(\theta_0, s)\partial_s\Theta(\theta_0, s)$ and $\Lambda_s := \partial_s\Lambda$ are smooth in $s$ and $C^1 \cap H^{3/2}$ in $\theta_0$. Inside $\Phi_{\varrho_\pm}[\alpha R_\pm']$, Taylor-splitting the smooth prefactor $\alpha(\theta_0, s) = \alpha(\theta_0, 0) + s\,\partial_s\alpha(\theta_0, 0) + O(s^2)$ sends the $s^0$ piece to Lemma~\ref{lem:exp-onsager}(3), the $s^1$ piece directly to Lemma~\ref{lem:exp-onsager}(2) (since $\Phi_{\varrho}[s\,g(\Theta)] = \frac{30}{\varrho}\int_0^1 u(1-u)^2[g(\Theta_+) - g(\Theta_-)]\,du = -\frac{2}{\varrho}\int_{-1}^1 \chi_3'(u)g(\Theta(\theta_0, \varrho u))\,du$ with continuous piecewise-$C^1$ unit-mass kernel $\chi_3(u) := \frac{5}{4}(1-|u|)_+^3(1+3|u|)$ on $[-1, 1]$), and the $O(s^2)$ piece directly to a $C^0$ limit. For $\Phi_{\varrho_\pm}[\Lambda_s R_\pm]$, setting $H(\theta_0, s) := \Lambda_s(\theta_0, s)R_\pm(\Theta(\theta_0, s))$ (which is $C^1$ in $s$) and integrating by parts once in $s$ via $(\varrho_\pm - s)^2 = (-\frac{1}{3}(\varrho_\pm - s)^3)'$ (both boundary terms vanish at $s = 0$ and $s = \varrho_\pm$) gives $\Phi_{\varrho_\pm}[\Lambda_s R_\pm] = \frac{10}{\varrho_\pm}\int_0^1 (1-u)^3[\partial_s H(\theta_0, \varrho_\pm u) - \partial_s H(\theta_0, -\varrho_\pm u)]\,du = -\frac{1}{\varrho_\pm}\int_{-1}^1 \chi_2'(u)\partial_s H(\theta_0, \varrho_\pm u)\,du$ with continuous piecewise-$C^1$ unit-mass kernel $\chi_2(u) := \frac{5}{2}(1-|u|)_+^4$ on $[-1,1]$; splitting $\partial_s H = (\Lambda_s\partial_s\Theta)R_\pm'(\Theta) + \Lambda_{ss} R_\pm(\Theta)$ sends the $s^0$ part of $(\Lambda_s\partial_s\Theta)R_\pm'(\Theta)$ to Lemma~\ref{lem:exp-onsager}(2), while its $O(s)$ remainder and the $C^1$-in-$s$ term $\Lambda_{ss} R_\pm(\Theta)$ converge uniformly in $C^0(S^1)$. Similarly, inside $\Psi_{\varrho_\pm}^{(1)}[\hat{R}_\pm']$, the $s^0$ piece of $\alpha R_\pm'$ feeds Lemma~\ref{lem:exp-onsager}(2), while its $O(s)$ remainder and the $C^1$-in-$s$ term $\Lambda_s R_\pm(\Theta)$ converge uniformly in $C^0(S^1)$. Substituting $R_\pm'(\theta) = a_\pm(\theta)q'(\theta) + r_\pm(\theta)$ from~\eqref{eq:exp-single-h12} and applying Friedrichs' commutator (Lemma~\ref{lem:exp-onsager}(1)) reduces every $q_\varepsilon''$ coefficient arising from $-(W c_1^2)'$ (where $W$ depends on $(\varphi, \tilde{h}, \tilde{h}', \tilde{h}'', q)$, and $\tilde{h}'' = \tilde{h}^{-3}(1-q^2)^{-1} - \tilde{h}$ makes $\tilde{h}''' = \tilde{R}' - \tilde{h}'$ linear in $q'$ with $C^1 \cap H^{3/2}$ coefficients), from the $s^1$ piece of $\Phi_{\varrho_\pm}[\alpha R_\pm']$ and the $(\Lambda_s\partial_s\Theta)R_\pm'$ piece of $\Phi_{\varrho_\pm}[\Lambda_s R_\pm]$, and from $\kappa_1 \Psi_{\varrho_\pm}^{(1)}[\hat{R}_\pm']$ to the linear-in-$q'$ form: specifically, the $s^0$ piece of $\Phi_{\varrho_\pm}[\alpha R_\pm']$ feeds Lemma~\ref{lem:exp-onsager}(3) (contributing $A_0 q_\varepsilon''$ and, through $\tilde{h}'''$ in $-(W c_1^2)'$, part of $A_1 q' q_\varepsilon''$), the $s^1$ piece of $\Phi_{\varrho_\pm}[\alpha R_\pm']$, the $(\Lambda_s\partial_s\Theta)R_\pm'$ piece of $\Phi_{\varrho_\pm}[\Lambda_s R_\pm]$, and $\kappa_1 \Psi_{\varrho_\pm}^{(1)}[\hat{R}_\pm']$ feed Lemma~\ref{lem:exp-onsager}(2) (contributing the remaining $A_1 q' q_\varepsilon''$ and $A_0 q_\varepsilon''$ terms), and all $O(s^2)$ pieces, $O(s)$ remainders, $\Lambda_{ss} R_\pm$ and $\Psi_{\varrho_\pm}^{(1)}[\Lambda_s R_\pm]$ limits, and Friedrichs commutators collect into $B$. Grouping all terms containing $q'$ into $A_1 q' q_\varepsilon''$ yields
\[
\int_{S^1}\Bigl[\bigl(A_0(\theta;\varphi) + A_1(\theta;\varphi)q'(\theta)\bigr)q_\varepsilon''(\theta) + B(\theta;\varphi)\Bigr]\,d\theta = o(1),
\]
where $A_0, A_1 \in C^1 \cap H^{3/2}(S^1)$ depend smoothly only on $(\varphi, \varphi', \tilde{h}, \tilde{h}', \tilde{h}'', q)$ and $B \in C^0(S^1)$ depends smoothly on $(\varphi, \varphi', \varphi'', \tilde{h}, \tilde{h}', \tilde{h}'', \tilde{h}''', q, q')$. Integrating $A_0 q_\varepsilon''$ by parts once, applying Lemma~\ref{lem:exp-onsager}(1) to $A_1 q' q_\varepsilon''$, and letting $x = \varepsilon \to 0^+$ yields an explicit integral functional
\[
\mathcal{L}[q, \tilde{h}; \varphi] := \int_{S^1}\left(-A_0'(\theta;\varphi)\,q'(\theta) - \frac{1}{2}A_1'(\theta;\varphi)\,q'(\theta)^2 + B(\theta;\varphi)\right) d\theta = 0 \qquad (\forall\,\varphi \in C^\infty(S^1)),
\]
continuous in $(q, \tilde{h}, \varphi) \in C^1(\overline{I}) \times C^3(\overline{I}) \times C^2(\overline{I})$. On any small $I = (\theta_*-\delta, \theta_*+\delta)$ with smooth $q_\varepsilon \to q$ in $C^1(\overline{I})$, solving $\tilde{h}_\varepsilon'' + \tilde{h}_\varepsilon = \tilde{h}_\varepsilon^{-3}(1-q_\varepsilon^2)^{-1}$ with $(\tilde{h}_\varepsilon, \tilde{h}_\varepsilon')(\theta_*) = (\tilde{h}, \tilde{h}')(\theta_*)$ gives $\tilde{h}_\varepsilon \to \tilde{h}$ in $C^3(\overline{I})$. By~\eqref{eq:exp-W0} and two integrations by parts, for every $\varphi \in C_c^\infty(I)$:
\[
\mathcal{L}[q_\varepsilon, \tilde{h}_\varepsilon; \varphi] = \int_I \varphi\,\frac{d\mathcal{C}_\varepsilon}{d\theta}\,d\theta = \int_I \left[3 q_\varepsilon\dot{q}_\varepsilon(w_\varepsilon^2\varphi')' + \left(4\dot{q}_\varepsilon^2 - \frac{288}{1-q_\varepsilon^2}\right)\varphi'\right]\,d\theta.
\]
Letting $\varepsilon \to 0^+$, summing over a partition of unity on $S^1$, and extending by $C^2$-density to $\varphi(\theta) := \psi(\tau(\theta)) \in C^4(S^1) \subset C^2(S^1)$ ($\psi \in C^\infty(\R/T\Z)$) gives $\int_0^T [3 q\dot{q}\ddot{\psi} + (4\dot{q}^2 - \frac{288}{1-q^2})\dot{\psi}]\,d\tau = 0$, which by the du Bois-Reymond lemma is~\eqref{eq:exp-cons}.
\end{proof}

\begin{proposition}[Radon invariance of $H(f)$ and $x^{4/3}$-cancellation]\label{prop:exp-H}
Assume $q \not\equiv 0$ and set $\sigma := \max_\tau q(\tau)^2 \in (0,1)$, $\tilde{V}(z) := 192\sum_{n=1}^\infty \frac{z^n}{2n - 2/3}$ ($z \in (-1,1)$), and $H(f) := \dot{f}^2/f^3 = 4\frac{q^2}{1 - q^2}\dot{q}^2$. Then $H(f(\theta_2)) = H(f(\theta_1))$ everywhere, and~\eqref{eq:exp-cons} forces a contradiction.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:exp-radon}, $f(\tau_2) = K^4/f(\tau_1)$ and $\frac{d\tau_2}{d\tau_1} = \frac{f(\tau_1)}{K^2}$; differentiating gives $\dot{f}(\tau_2) = -\frac{K^6}{f(\tau_1)^3}\dot{f}(\tau_1)$, so $H(f(\tau_2)) = H(f(\tau_1))$. On any connected component $J = (\tau_a, \tau_b)$ of $\{q \neq 0\}$ (bounded with $q(\tau_a) = q(\tau_b) = 0$; WLOG $q > 0$ on $J$), rewriting~\eqref{eq:exp-cons} as $3(q\dot{q})^\bullet = 4\dot{q}^2 + K_0 - \frac{288}{1-q^2} \in C^0(J)$ upgrades $q \in C^2(J)$ classically, and multiplying by $\frac{2}{3}q^{-5/3}\dot{q}$ integrates to $\dot{q}^2 = E_0 - \tilde{V}(q^2) + A_J |q|^{2/3}$ ($E_0 := 288 - K_0$).

Because $\theta_2$ is bijective and $f(\theta_1)f(\theta_2) = K^4$, we have $K^4 = f_{\min}f_{\max} = (1-\sigma)^{-1}$. Letting $\tau_1 \to \tau_a^+$ in $J$ ($x := q(\tau_1)^2 \to 0^+$), we have $f(\theta_2) = \frac{1-x}{1-\sigma} \to f_{\max}$, so $\theta_2(\theta_1) \to \theta_*$ with $q(\theta_*)^2 = \sigma > 0$, strictly inside a single component $J^*$ where $\dot{q}(\theta_*) = 0$ and $g_{J^*}(\sigma) = 0$ for the real-analytic function $g_{J^*}(z) := E_0 - \tilde{V}(z) + A_{J^*} z^{1/3}$ near $z = \sigma$. Since $q(\theta_2)^2 = \frac{\sigma-x}{1-x} = \sigma - (1-\sigma)x + O(x^2)$ and $\frac{q(\theta_2)^2}{1 - q(\theta_2)^2} = \frac{\sigma-x}{1-\sigma}$, expanding as $x \to 0^+$ gives
\[
H\bigl(f(\theta_2)\bigr) = 4\sigma\left(\tilde{V}'(\sigma) - \tfrac{1}{3}A_{J^*}\sigma^{-2/3}\right)x + O(x^2),
\qquad
H\bigl(f(\theta_1)\bigr) = 4 E_0 x + 4 A_J x^{4/3} + O(x^2).
\]
Equating forces $E_0 = \sigma(\tilde{V}'(\sigma) - \frac{1}{3}A_{J^*}\sigma^{-2/3})$ at order $x^1$, and then dividing by $4x^{4/3}$ forces $A_J = 0$ on \emph{every} component $J$ (including $J^*$). Setting $A_{J^*} = 0$ gives simultaneously $E_0 = \tilde{V}(\sigma)$ and $E_0 = \sigma\tilde{V}'(\sigma)$, forcing $0 = \sigma\tilde{V}'(\sigma) - \tilde{V}(\sigma) = 192\sum_{n=2}^\infty \frac{(n-1)\sigma^n}{2n - 2/3} > 0$, a contradiction.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:exp-q2}]
Proposition~\ref{prop:exp-H} forces $\sigma = 0$, so $q \equiv 0$, $R(\theta+\pi) = R(\theta)$, and $(\gamma(\theta)+\gamma(\theta+\pi))' = 0$: the rescaled oval is centrally symmetric about some $p_0$. Translating $p_0 \mapsto 0$ gives $f = R h^3 \equiv 1$, i.e., $h'' + h = h^{-3}$, whose first integral is $(h')^2 + h^2 + h^{-2} \equiv E \ge 2$. Setting $W := h^2 > 0$ gives $W'' = 2(h')^2 + 2 h h'' = 2E - 4W \implies W'' + 4W = 2E$. Every $2\pi$-periodic positive solution has the form $W(\theta) = e(\theta)^T M e(\theta)$ ($M \succ 0$), so $h(\theta) = \sqrt{e(\theta)^T M e(\theta)}$, $h'(\theta) = (e^T M t)/h$, and $\gamma(\theta) = h e + h' t = M e(\theta)/h(\theta)$ satisfies $\gamma(\theta)^T M^{-1}\gamma(\theta) = 1$. Thus $\gamma$ is an ellipse.
\end{proof}

\section{Proof of Theorem~\ref{thm:exp-gkt}: full GKT rigidity at \texorpdfstring{$C^2 \cap H^{5/2}$}{C2 cap H5/2}}\label{sec:exp-gkt}

Using a second canonical pair of directions $v_4^\pm(u)$ that creates an exact $4$-cycle of chords yields one extra relation between opposite arcs, lowering the required smoothness by a full derivative (Step~A: classical proof in $C^3$; Step~B: distributional bootstrap down to $C^2 \cap H^{5/2}$).

\begin{lemma}[Exact $4$-cycle and regularity of $v_4^\pm(u)$]\label{lem:exp-v4}
Let $\gamma \in C^2$ be strictly convex with $F_{u,v_2(u)}^2 = \id$. For every $u = t(\theta_u)$ with conjugate angle $\theta_2(\theta_u) \in (\theta_u, \theta_u+\pi)$, there exist unique directions $v_4^\pm(u)$ with angles $\theta_{v_4^+}(u) \in (\theta_u, \theta_2)$ and $\theta_{v_4^-}(u) \in (\theta_2, \theta_u+\pi)$ such that, writing $P_1 := f_v(A_u)$, we have $P_2 := f_v(B_u) = f_u(P_1)$. At each $v \in \{v_4^\pm(u)\}$, $\{A_u, P_2, B_u, P_1\}$ is an exact $4$-cycle of $F_{u,v}$ (so topological conjugacy to a rotation forces $F_{u,v}^4 = \id$ directly, without Denjoy theory), and $\theta_{v_4^\pm}, \ell_{P_1^\pm}, \ell_{P_2^\pm} \in C^1(S^1)$ (and in $C^2(S^1)$ if $\gamma \in C^3$).
\end{lemma}

\begin{proof}
Set $G(u,v) := (f_v(A_u) - f_v(B_u))\cdot e(\theta_u)$. As $\theta_v$ increases from $\theta_u$ to $\theta_2(\theta_u)$, $P_1(v) = f_v(A_u)$ moves strictly down the left arc from $A_u$ to $B_u$ while $P_2(v) = f_v(B_u)$ moves strictly up the right arc from $B_u$ to $A_u$, so $G(u,v)$ decreases strictly from $+w(\theta_u)$ to $-w(\theta_u)$, yielding a unique root $v_4^+(u)$ (and symmetrically $v_4^-(u)$ on $(\theta_2, \theta_u+\pi)$). Since $v \notin \{u, v_2(u)\}$, the four points $A_u, P_2, B_u, P_1$ are distinct and form the exact $4$-cycle $A_u \mapsto P_2 \mapsto B_u \mapsto P_1 \mapsto A_u$ of $F_{u,v}$ (Figure~\ref{fig:exp-q4}), forcing rotation number $\pm 1/4$ and hence $F_{u,v}^4 = \id$ under topological conjugacy to a rotation. By Lemma~\ref{lem:exp-kappa} ($\kappa > 0$), $\gamma(\ell) \in C^2$ (resp.\ $C^3$) and $\ell_{A_u}(u) \in C^1$ (resp.\ $C^2$); since $P_1 \neq A_u$ is not a $v$-tangency point and $P_1, P_2$ move vertically in opposite directions ($\partial_{\theta_v} G \neq 0$), two applications of the implicit function theorem yield $\theta_{v_4^\pm}, \ell_{P_1^\pm}, \ell_{P_2^\pm} \in C^1(S^1)$ (resp.\ $C^2(S^1)$).
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=0.96, font=\small, >=stealth]
  \draw[very thick, blue!70!black, domain=0:360, samples=160, variable=\t]
    plot ({1.75*cos(\t) + 0.30*sin(\t)}, {1.50*sin(\t)});

  \draw[dashed, black!55] (-2.35, 1.50) -- (2.35, 1.50);
  \draw[dashed, black!55] (-2.35, -1.50) -- (2.35, -1.50);

  \coordinate (A) at (0.30, 1.50);
  \coordinate (B) at (-0.30, -1.50);
  \coordinate (P1) at (-1.75, 0.00);
  \coordinate (P2) at (1.75, 0.00);

  \draw[very thick, orange!85!black] (A) -- (P1) node[midway, below right, font=\scriptsize] {$f_v$};
  \draw[very thick, orange!85!black] (B) -- (P2) node[midway, above left, font=\scriptsize] {$f_v$};
  \draw[very thick, holdsK!55!black] (P1) -- (P2) node[midway, above, font=\scriptsize] {$f_u$};
  \draw[thin, red!55, dotted] (A) -- (B) node[pos=0.22, right=2pt, font=\scriptsize, red!65!black] {$A_u B_u$};

  \fill[black] (A) circle (2.2pt) node[above right, font=\scriptsize] {$A_u$};
  \fill[black] (B) circle (2.2pt) node[below left, font=\scriptsize] {$B_u$};
  \fill[black] (P1) circle (2.2pt) node[left=3pt, font=\scriptsize] {$P_1 = f_v(A_u)$};
  \fill[black] (P2) circle (2.2pt) node[right=3pt, font=\scriptsize] {$P_2 = f_v(B_u)$};

  \node[anchor=west, draw=black!35, fill=black!3, rounded corners=3pt, inner sep=7pt, align=left, font=\footnotesize] at (4.10, 0.00) {%
    \textbf{Four chord steps for $v = v_4^+(u)$:}\\[4pt]
    $A_u \xrightarrow{f_v} P_1 \xrightarrow{f_u} P_2 \xrightarrow{f_v} B_u \xrightarrow{f_u} B_u$\\[3pt]
    {\scriptsize($f_u$ leaves the tangency points $A_u, B_u$ fixed)}\\[6pt]
    \textbf{Four-step orbit of $F_{u,v} = f_u \circ f_v$:}\\[3pt]
    $A_u \xmapsto{F_{u,v}} P_2 \xmapsto{F_{u,v}} B_u \xmapsto{F_{u,v}} P_1 \xmapsto{F_{u,v}} A_u$
  };
\end{tikzpicture}
\caption{The order-$4$ direction $v = v_4^+(u)$ (one of the two directions of Lemma~\ref{lem:exp-v4}; drawn on an ellipse) satisfies $(f_v(A_u) - f_v(B_u))\cdot e(\theta_u) = 0$, creating an exact $4$-cycle $\{A_u, P_2, B_u, P_1\}$ of $F_{u,v} = f_u \circ f_v$. Because $f_u$ fixes $A_u$ and $B_u$, the orbit traces the same three chords forth and back (dotted red line: the affine diameter $A_u B_u$). Under $F_{u,v}^4 = \id$, this closed four-step path gives the extra relation that lets Section~\ref{sec:exp-gkt} lower the required smoothness by one full derivative, down to $C^2 \cap H^{5/2}$.}
\label{fig:exp-q4}
\end{figure}

\subsection{Step A: Classical proof of Theorem~\ref{thm:exp-gkt} in \texorpdfstring{$C^3$}{C3} (distribution-free)}

Assume $\gamma \in C^3$ satisfies $F_{u,v_2(u)}^2 = \id$ and $F_{u,v_4^\pm(u)}^4 = \id$. By Lemmas~\ref{lem:exp-kappa}, \ref{lem:exp-x3}, and Proposition~\ref{prop:exp-radon}, $\kappa > 0$, $h \in C^3$, $m \in C^2$, $R, u_\pm \in C^1$, $u_+' + u_-' = 3m(u_+ + u_-) \in C^2(S^1)$, and $f = f_{\min}/(1-q^2)$. Fix $\theta_0 \in S^1$, $u = t(\theta_0)$, and $v \in \{v_4^\pm(u)\}$ with shear $m_4(\theta_0) := -\cot(\theta_{v_4^\pm}(\theta_0)-\theta_0) \in C^2$ ($v \parallel e(\theta_0) + m_4 t(\theta_0)$). In sheared coordinates $X := \Delta x - m_4\Delta y$, $y := \Delta y$: near $A$, $y = -Y_T(X)$ has $a_3/a_2 = -m_4 u_+ + \frac{1}{3}u_+'$; near $B$ ($\eta := X - X_B$), $y = -w + Y_B(\eta)$ has $b_3/b_2 = +m_4 u_- - \frac{1}{3}u_-'$; near $P_1, P_2$ (neither having tangent $u$ or $v$), $\gamma$ is given by $C^3$ graphs $y = y_1 + \phi_1(X)$ and $y = y_1 + \phi_2(\eta)$ with $m_1 := \phi_1'(0), n_1 := \phi_2'(0) \in \R \setminus \{0\}$ and $m_2 := \frac{1}{2}\phi_1''(0), n_2 := \frac{1}{2}\phi_2''(0)$. Thus $\Phi(X) := \phi_2^{-1}(\phi_1(X)) = \lambda X + c_2 X^2 + o(X^2)$ has $\lambda := m_1/n_1 \in C^2(S^1; \R\setminus\{0\})$ and $c_2 := \frac{m_2}{n_1} - \frac{n_2 m_1^2}{n_1^3} \in C^1(S^1)$.

Tracing $Q_0 = (X, -Y_T(X))$ near $A$ under $F_{u,v}^4 = \id$ yields the local conjugacy $\Phi(\iota_A(X)) = \iota_B(\Phi(X))$ between $\iota_A(X) = -X - \frac{a_3}{a_2}X^2 + o(X^2)$ and $\iota_B(\eta) = -\eta - \frac{b_3}{b_2}\eta^2 + o(\eta^2)$. Equating $O(X^2)$ coefficients gives $\frac{a_3}{a_2} - \lambda\frac{b_3}{b_2} = \frac{2 c_2}{\lambda}$, i.e.,
\begin{equation}\label{eq:exp-q4-ode}
u_+'(\theta_0) + \lambda_\pm(\theta_0)\,u_-'(\theta_0) = 3 m_4(\theta_0)\bigl(u_+(\theta_0) + \lambda_\pm(\theta_0)\,u_-(\theta_0)\bigr) + \frac{6 c_2(\theta_0)}{\lambda_\pm(\theta_0)} \in C^1(S^1).
\end{equation}
Subtracting $u_+' + u_-' \in C^2(S^1)$ yields $(\lambda_\pm - 1)u_-' \in C^1(S^1)$. Set $Z := \{\theta \in S^1 : \lambda_+(\theta) = \lambda_-(\theta) = 1\}$ (closed) and $U_{\neq} := S^1 \setminus Z$ (open):
\begin{enumerate}
\item On $U_{\neq}$, dividing by $\lambda_\pm - 1 \in C^2$ gives $u_-', u_+' \in C^1(U_{\neq})$, hence $R \in C^2$ near $\theta_0$ and $\theta_0 + \pi$: $\gamma$ is locally $C^4$ on $U_{\neq}$.
\item On $\intr(Z)$ (using \emph{only} $\gamma \in C^2$, $\kappa > 0$, and $f = f_{\min}/(1-q^2)$): for every $\theta \in \intr(Z)$, $\lambda_+(\theta) = 1$ means $m_1^+ = n_1^+$ (parallel tangents at $P_1^+, P_2^+$), so strict convexity makes $P_1^+, P_2^+$ antipodal in the Gauss map with $P_1^+ P_2^+ \parallel u$; by Radon involution ($v_2^2 = \id$), $\{P_1^+, P_2^+\} = \{C_{v_2}, C'_{v_2}\}$ (the two $v_2(u)$-tangency points), and symmetrically $\{P_1^-, P_2^-\} = \{C_{v_2}, C'_{v_2}\}$. Since $v_4^+ \neq v_4^-$, $P_1^+ \neq P_1^-$, so WLOG $P_1^+ = C_{v_2}, P_2^+ = C'_{v_2}$ and $P_1^- = C'_{v_2}, P_2^- = C_{v_2}$: hence $A C_{v_2} \parallel B C'_{v_2}$ and $A C'_{v_2} \parallel B C_{v_2}$, so $(A, C_{v_2}, B, C'_{v_2})$ is a parallelogram. Its diagonals bisect each other: $M(\theta) := \frac{1}{2}(\gamma(\theta)+\gamma(\theta+\pi)) = M(\theta_2(\theta))$ on $\intr(Z)$. Differentiating via $M, \theta_2 \in C^1(S^1)$ (Lemma~\ref{lem:exp-kappa} and Proposition~\ref{prop:exp-radon}) gives $D(\theta_2(\theta))\theta_2'(\theta)t(\theta_2(\theta)) = D(\theta)t(\theta)$; linear independence of $t(\theta), t(\theta_2(\theta))$ forces $D \equiv 0$, $q \equiv 0$, hence $\tilde{h}'' + \tilde{h} = f_{\min}\tilde{h}^{-3}$ on $\intr(Z)$, so $\tilde{h}, R \in C^\omega(\intr(Z))$: $\gamma$ is locally $C^\omega \subset C^4$ on $\intr(Z)$.
\item Thus $S_{C^4}^{\mathrm{graph}}(\gamma) \subset \gamma(\partial Z)$ is nowhere dense in $\gamma$. Lemma~\ref{lem:exp-prop} in Section~\ref{sec:exp-c0} (whose proof uses only $F_{u,v_2(u)}^2 = \id$ and Theorems~\ref{thm:exp-c0c1}--\ref{thm:exp-c0sym}, and does not use Theorem~\ref{thm:exp-gkt}) forces $\gamma$ to be globally $C^4 \subset C^3 \cap H^{7/2}$, and Theorem~\ref{thm:exp-q2} concludes $\gamma$ is an ellipse.
\end{enumerate}

\subsection{Step B: Critical endpoint \texorpdfstring{$C^2 \cap H^{5/2}$}{C2 cap H5/2}}

Now assume $\gamma \in C^2 \cap H^{5/2}$ satisfies $F_{u,v_2(u)}^2 = \id$ and $F_{u,v_4^\pm(u)}^4 = \id$. By Lemmas~\ref{lem:exp-kappa}, \ref{lem:exp-h12}(2), and~\ref{lem:exp-v4}: $\kappa \ge \kappa_{\min} > 0$, $R, u_\pm \in C^0 \cap H^{1/2}(S^1)$, $h, w, \tilde{h} \in C^2 \cap H^{5/2}(S^1)$, $m, m_4 \in C^1(S^1)$, $\lambda_\pm \in C^1(S^1; \R\setminus\{0\})$, $c_2 \in C^0(S^1)$, and $\Phi(X;\theta_0) = \lambda_\pm(\theta_0)X + c_2(\theta_0)X^2 + o(X^2)$ uniformly on $S^1$.

\begin{lemma}[Universal $C^2$ order-$4$ midpoint comparison]\label{lem:exp-q4-mid}
For every $C^2$ strictly convex oval with $\kappa > 0$ satisfying $F_{u,v_4^\pm(u)}^4 = \id$, let $p_T(r)$ (resp.\ $p_B(s)$) denote the midpoint of the horizontal $u$-chord of half-length $r > 0$ near $A$ (resp.\ half-length $s > 0$ near $B$) in the $m_4$-sheared frame, solving $Y_T(p_T(r)+r) = Y_T(p_T(r)-r)$ (resp.\ $Y_B(p_B(s)+s) = Y_B(p_B(s)-s)$). Then uniformly in $\theta_0 \in S^1$:
\begin{equation}\label{eq:exp-mid-cmp}
\frac{p_T(r)}{r^2} - \lambda_\pm(\theta_0)\,\frac{p_B\bigl(|\lambda_\pm(\theta_0)| r\bigr)}{\bigl(|\lambda_\pm(\theta_0)| r\bigr)^2} = -\frac{c_2(\theta_0)}{\lambda_\pm(\theta_0)} + o(1) \qquad (r \to 0^+).
\end{equation}
\end{lemma}

\begin{proof}
Write $\lambda := \lambda_\pm(\theta_0)$. Since $|p_T(r)| < r$, uniform equicontinuity of $Y_T''$ gives $Y_T(p_T(r)\pm r) = \frac{1}{2}u_+(p_T(r)\pm r)^2 + o(r^2)$, forcing $|p_T(r)| = o(r)$ (and $|p_B(s)| = o(s)$) uniformly. Differentiating $Y_B(p_B(s)+s) = Y_B(p_B(s)-s)$ yields
\[
p_B'(s) = -\frac{Y_B'(p_B(s)+s) + Y_B'(p_B(s)-s)}{Y_B'(p_B(s)+s) - Y_B'(p_B(s)-s)} = -\frac{2u_- p_B(s) + o(s)}{2u_- s + o(s)} = o(1) \qquad \text{uniformly in }\theta_0.
\]
By $F_{u,v_4^\pm}^4 = \id$, $\eta_1 := \Phi(p_T+r)$ and $\eta_2 := \Phi(p_T-r)$ are $u$-chord endpoints of $Y_B$ with midpoint $p_B(\tilde{r}) = \frac{1}{2}(\eta_1+\eta_2) = \lambda p_T(r) + c_2 r^2 + o(r^2)$ and half-chord $\tilde{r} = \frac{1}{2}|\eta_1-\eta_2| = |\lambda|r + o(r^2)$ uniformly. By the mean value theorem, $|p_B(\tilde{r}) - p_B(|\lambda|r)| \le (\sup|p_B'|)|\tilde{r} - |\lambda|r| = o(r^2)$ uniformly. Dividing $p_B(|\lambda|r) = \lambda p_T(r) + c_2 r^2 + o(r^2)$ by $\lambda r^2$ (using $\frac{1}{\lambda r^2} = \frac{\lambda}{(|\lambda|r)^2}$) gives~\eqref{eq:exp-mid-cmp}.
\end{proof}

Fix $m_*, \mu \in C^1(S^1)$ ($\mu > 0$). With $\varepsilon := r > 0$, $R_\varepsilon := R * \rho_\varepsilon$, $e_\varepsilon := R - R_\varepsilon$, Lemma~\ref{lem:exp-h12}(3) and uniform continuity of $R$ give
\begin{equation}\label{eq:exp-moll-R}
\|e_\varepsilon\|_{L^2} = o(r^{1/2}), \qquad \|R_\varepsilon'\|_{L^2} = o(r^{-1/2}), \qquad \|e_\varepsilon\|_\infty = o(1), \qquad \|R_\varepsilon'\|_\infty = o(r^{-1}).
\end{equation}
Define the smooth regularized endpoint $\phi_{0,\varepsilon}^\pm(\theta_0) := b_\varepsilon^\pm(\theta_0)r$ with $b_\varepsilon^\pm := \mu/R_{\pm,\varepsilon}$; then $\|(b_\varepsilon^\pm)'\|_\infty = o(r^{-1})$ and $\|(b_\varepsilon^\pm)'\|_{L^2} = o(r^{-1/2})$, so $\theta_0 \mapsto \theta_0 \pm \sigma b_\varepsilon^\pm(\theta_0)r$ ($\sigma \in [0,1]$) is a smooth diffeomorphism of $S^1$ with derivative in $[\frac{1}{2}, \frac{3}{2}]$ for small $r > 0$.

\begin{lemma}[Direct parametric $L^1(S^1)$ midpoint expansion at $C^2 \cap H^{5/2}$]\label{lem:exp-mid-L1}
For every $C^2 \cap H^{5/2}$ oval ($\kappa > 0$) and $m_*, \mu \in C^1(S^1)$ ($\mu > 0$), as $r \to 0^+$:
\begin{align}
\frac{p_T(\mu r)}{(\mu r)^2} &= \frac{1}{2}m_* u_+ + \frac{1}{2\mu^2 r^2 \phi_{0,\varepsilon}^+}\int_0^{\phi_{0,\varepsilon}^+} (\phi_{0,\varepsilon}^+ - s)\bigl[R_+(\theta_0+s) - R_+(\theta_0-s)\bigr]\,ds + \mathcal{E}_r^+(\theta_0), \label{eq:exp-pT}\\
\frac{p_B(\mu r)}{(\mu r)^2} &= -\frac{1}{2}m_* u_- - \frac{1}{2\mu^2 r^2 \phi_{0,\varepsilon}^-}\int_0^{\phi_{0,\varepsilon}^-} (\phi_{0,\varepsilon}^- - s)\bigl[R_-(\theta_0+s) - R_-(\theta_0-s)\bigr]\,ds + \mathcal{E}_r^-(\theta_0), \label{eq:exp-pB}
\end{align}
where $\|\mathcal{E}_r^\pm\|_{L^1(S^1)} \to 0$ as $r \to 0^+$.
\end{lemma}

\begin{proof}
We prove~\eqref{eq:exp-pT} (writing $R := R_+$, $\phi_{0,\varepsilon} := \phi_{0,\varepsilon}^+$, $h_0 := \mu(\theta_0)r$); \eqref{eq:exp-pB} follows via $\theta_0 \mapsto \theta_0+\pi$ and negating $\eta = X - X_B$. Exact Gauss-angle integration in the $m_*$-sheared frame at $A = \gamma(\theta_0)$ gives $X(\phi) = \int_0^\phi R(\theta_0+s)(\cos s + m_*(\theta_0)\sin s)\,ds$ and $Y_T(\phi) = \int_0^\phi R(\theta_0+s)\sin s\,ds$. Let $\phi_1 > 0 > \phi_2$ solve $Y_T(\phi_1) = Y_T(\phi_2)$ and $X(\phi_1) - X(\phi_2) = 2h_0$, so $2p_T(h_0) = X(\phi_1) + X(\phi_2)$. Set $\phi_0 := h_0/R(\theta_0) = u_+\mu r$, $\phi_1 = \phi_0 + \delta_1 = \phi_{0,\varepsilon} + \tilde{\delta}_1$, $\phi_2 = -\phi_0 + \delta_2 = -\phi_{0,\varepsilon} + \tilde{\delta}_2$, $C_0 := 2\max(\mu/R)$, $\Delta(\theta_0, s) := R(\theta_0+s) - R(\theta_0)$, and $H_h(\theta_0) := \int_{-2h}^{2h}|\Delta(\theta_0, s)|\,ds$. By Lemma~\ref{lem:exp-h12}(3) and Minkowski, $\|H_{C_0 r}\|_{L^2} = o(r^{3/2})$ and $\|H_{C_0 r}\|_\infty = o(r)$.

\emph{(1) Bounds on $\tilde{\delta}_j$:} Uniform convergence gives $|\delta_1|, |\delta_2| = o(r)$ uniformly; splitting $R(\theta_0+s) = R(\theta_0) + \Delta(\theta_0, s)$ in $X(\phi_1)-X(\phi_2) = 2R\phi_0$ and $Y_T(\phi_1) = Y_T(\phi_2)$ yields $|\delta_1| + |\delta_2| \le C H_{C_0 r} + C r^3$. Since $|\phi_0 - \phi_{0,\varepsilon}| \le C r|e_\varepsilon|$, \eqref{eq:exp-moll-R} gives $\|\tilde{\delta}_1\|_{L^2} + \|\tilde{\delta}_2\|_{L^2} = o(r^{3/2})$ and $\|\tilde{\delta}_1\|_\infty + \|\tilde{\delta}_2\|_\infty = o(r)$.

\emph{(2) Shift-integral $L^1(S^1)$ bound:} For both signs $\pm$ and $j \in \{1, 2\}$,
\[
\left\|\int_{\pm\phi_{0,\varepsilon}(\theta_0)}^{\pm\phi_{0,\varepsilon}(\theta_0)+\tilde{\delta}_j(\theta_0)} |\Delta(\theta_0, s)|\,ds\right\|_{L^1(S^1)} = o(r^2).
\]
Indeed, split $\Delta(\theta_0, s) = (R_\varepsilon(\theta_0+s) - R_\varepsilon(\theta_0)) - e_\varepsilon(\theta_0) + e_\varepsilon(\theta_0+s)$. On $[-2C_0 r, 2C_0 r]$, $|R_\varepsilon(\theta_0+s)-R_\varepsilon(\theta_0)| \le M_\varepsilon(\theta_0) := \int_{-2C_0 r}^{2C_0 r}|R_\varepsilon'(\theta_0+t)|\,dt$ with $\|M_\varepsilon\|_{L^2} \le 4C_0 r\|R_\varepsilon'\|_{L^2} = o(r^{1/2})$, so $\int |\tilde{\delta}_j|(M_\varepsilon + |e_\varepsilon|) \le \|\tilde{\delta}_j\|_{L^2}(\|M_\varepsilon\|_{L^2} + \|e_\varepsilon\|_{L^2}) = o(r^2)$. For $e_\varepsilon(\theta_0+s)$, set $v_\pm(\theta_0) := \theta_0 \pm \phi_{0,\varepsilon}(\theta_0)$ ($v_\pm' \in [\frac{1}{2}, \frac{3}{2}]$) and let $\mathcal{M}g(u) := \sup_{0<\rho\le\pi}\frac{1}{2\rho}\int_{-\rho}^\rho |g(u+\tau)|\,d\tau$ be the centered Hardy--Littlewood maximal function on $S^1$~\cite{Stein1970}. Then $\int_{\pm\phi_{0,\varepsilon}}^{\pm\phi_{0,\varepsilon}+\tilde{\delta}_j}|e_\varepsilon(\theta_0+s)|\,ds \le 2|\tilde{\delta}_j(\theta_0)|(\mathcal{M}e_\varepsilon)(v_\pm(\theta_0))$, whose $L^1$-norm is at most $2\sqrt{2}\,C_{\mathrm{HL}}\|\tilde{\delta}_j\|_{L^2}\|e_\varepsilon\|_{L^2} = o(r^2)$. (In the $C^{2,\alpha}$ subcase with $\alpha > 1/2$, no maximal operator is needed: simply bound $|e_\varepsilon| \le \|e_\varepsilon\|_\infty = O(r^\alpha)$ to get $|\tilde{\delta}_j|\|e_\varepsilon\|_\infty = O(r^{1+2\alpha}) = o(r^2)$ pointwise.)

\emph{(3) Expansion around $\pm\phi_{0,\varepsilon}$:} Expanding $0 = Y_T(\phi_1) - Y_T(\phi_2)$ around $\pm\phi_{0,\varepsilon}$ via steps (1)--(2) gives $R(\theta_0)(\tilde{\delta}_1 + \tilde{\delta}_2) = -\frac{1}{\phi_{0,\varepsilon}}\int_0^{\phi_{0,\varepsilon}} s[R(\theta_0+s) - R(\theta_0-s)]\,ds + E_Y$ with $\|E_Y\|_{L^1} = o(r^2)$. Expanding $2p_T(h_0) = X(\phi_1) + X(\phi_2)$ around $\pm\phi_{0,\varepsilon}$ gives $\int_0^{\phi_{0,\varepsilon}}[R(\theta_0+s)-R(\theta_0-s)]\,ds + m_* u_+ h_0^2 + R(\theta_0)(\tilde{\delta}_1+\tilde{\delta}_2) + E_X$ with $\|E_X\|_{L^1} = o(r^2)$. Substituting $R(\tilde{\delta}_1+\tilde{\delta}_2)$ and dividing by $2h_0^2 = 2\mu^2 r^2$ yields~\eqref{eq:exp-pT}.
\end{proof}

\begin{lemma}[Critical $H^{1/2}$ variable-step distributional limit]\label{lem:exp-varstep}
Let $R \in C^0 \cap H^{1/2}(S^1)$ ($R > 0$, $u := 1/R$), $\mu, \psi \in C^1(S^1)$ ($\mu > 0$), and $\phi_{0,\varepsilon}(\theta_0) := b_\varepsilon(\theta_0)r$ ($b_\varepsilon := \mu/R_\varepsilon$, $\varepsilon = r$). Then
\[
\lim_{r \to 0^+} \int_{S^1} \frac{\psi(\theta_0)}{2\mu(\theta_0)^2 r^2 \phi_{0,\varepsilon}(\theta_0)}\int_0^{\phi_{0,\varepsilon}(\theta_0)} (\phi_{0,\varepsilon}(\theta_0) - s)\bigl[R(\theta_0+s) - R(\theta_0-s)\bigr]\,ds\,d\theta_0 = \frac{1}{6}\int_{S^1} \psi'(w)\,u(w)\,dw.
\]
\end{lemma}

\begin{proof}
Substituting $s = b_\varepsilon(\theta_0)r\tau$ ($\tau \in [0,1]$) gives $I(r) = \int_0^1 (1-\tau)\int_{S^1}\frac{\psi(\theta_0)}{2r\mu(\theta_0)R_\varepsilon(\theta_0)}[R(w_+(\theta_0)) - R(w_-(\theta_0))]\,d\theta_0\,d\tau$ with $w_\pm(\theta_0) := \theta_0 \pm b_\varepsilon(\theta_0)r\tau$ ($w_\pm' \in [\frac{1}{2}, \frac{3}{2}]$, inverse $\theta_0^\pm(w)$). By~\eqref{eq:exp-moll-R}, $\|\frac{d\theta_0^\pm}{dw} - 1\|_{L^2} = o(r^{1/2})$ and $\|R_\varepsilon(\theta_0^\pm(w)) - R_\varepsilon(w)\|_{L^2} = o(r^{1/2})$ uniformly in $\tau \in [0,1]$. Split $R = R_\varepsilon + e_\varepsilon$:
\begin{itemize}
\item \emph{Smooth part $R_\varepsilon$:} Integrating by parts in $\tau$ via $1-\tau = (-\frac{1}{2}(1-\tau)^2)'$ cancels $b_\varepsilon r = \mu r/R_\varepsilon$ against $\mu r$, leaving $\frac{1}{4}\int_0^1 (1-\tau)^2\int_{S^1}\frac{\psi(\theta_0)}{R_\varepsilon(\theta_0)^2}[R_\varepsilon'(w_+) + R_\varepsilon'(w_-)]\,d\theta_0\,d\tau$. Changing variables $w = w_\pm(\theta_0)$ gives $\|\frac{\psi(\theta_0^\pm)}{R_\varepsilon(\theta_0^\pm)^2}\frac{d\theta_0^\pm}{dw} - \frac{\psi(w)}{R_\varepsilon(w)^2}\|_{L^2} = o(r^{1/2})$, which pairs against $R_\varepsilon'(w)$ with $o(1)$ error, leaving $\frac{1}{6}\int_{S^1}\frac{\psi R_\varepsilon'}{R_\varepsilon^2}\,dw + o(1) = \frac{1}{6}\int_{S^1}\frac{\psi'}{R_\varepsilon}\,dw + o(1) \to \frac{1}{6}\int_{S^1}\psi' u\,dw$.
\item \emph{Rough part $e_\varepsilon$:} With $G(\theta_0) := \frac{\psi(\theta_0)}{2\mu(\theta_0)R_\varepsilon(\theta_0)}$ and $w = w_\pm(\theta_0)$, $\|G(\theta_0^\pm)\frac{d\theta_0^\pm}{dw} - G(w)\|_{L^2} = o(r^{1/2})$; subtracting $-$ from $+$ cancels $G(w)$ identically, so Cauchy--Schwarz against $\frac{1}{r}e_\varepsilon(w)$ gives $\frac{1}{r}o(r^{1/2})o(r^{1/2}) = o(1)$. \qedhere
\end{itemize}
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:exp-gkt}]
\emph{(1) Order-$2$ and Radon symmetrization:} For any $\varphi \in C^1(S^1)$, testing $\frac{p_T(r) - p_B(r)}{r^2} = 0$ ($m_* = m, \mu \equiv 1$) via Lemmas~\ref{lem:exp-mid-L1}--\ref{lem:exp-varstep} yields $\frac{1}{2}\int \varphi m(u_+ + u_-) + \frac{1}{6}\int \varphi'(u_+ + u_-) = 0$; taking $\varphi = \chi/w^3 \in C^1(S^1)$ ($\chi \in C^\infty(S^1)$) gives $\int \chi'\frac{u_+ + u_-}{w^3} = 0$, hence $u_+ + u_- = C w^3$ and $f = f_{\min}/(1-q^2)$ classically (Proposition~\ref{prop:exp-radon}).

\emph{(2) Distributional order-$4$:} Testing~\eqref{eq:exp-mid-cmp} ($m_* = m_4$) against $\varphi \in C^\infty(S^1)$ via Lemmas~\ref{lem:exp-mid-L1}--\ref{lem:exp-varstep} (top: $\psi = \varphi, \mu \equiv 1$; bottom: $\psi = \lambda_\pm\varphi \in C^1, \mu = |\lambda_\pm| \in C^1$) yields $u_+' + \lambda_\pm u_-' = 3m_4(u_+ + \lambda_\pm u_-) + \frac{6c_2}{\lambda_\pm}$ in $\mathcal{D}'(S^1)$. Subtracting $u_+' + u_-' = 3m(u_+ + u_-)$ gives $(\lambda_\pm - 1)u_-' = F_\pm \in C^0(S^1)$ in $\mathcal{D}'(S^1)$.

\emph{(3) Two-stage propagation bootstrap:} On $\{\lambda_+ \neq 1\}$, for any $\chi \in C_c^\infty(\{\lambda_+ \neq 1\})$, approximating $\varphi := \chi/(\lambda_+ - 1) \in C_c^1(S^1)$ in $C^1(S^1)$ by $\varphi_n \in C^\infty(S^1)$ gives $-\int \chi' u_- = \lim -\int ((\lambda_+-1)\varphi_n)' u_- = \lim \int F_+\varphi_n = \int \frac{F_+}{\lambda_+ - 1}\chi$, so $u_-' = \frac{F_+}{\lambda_+ - 1} \in C^0$ (and symmetrically on $\{\lambda_- \neq 1\}$). Hence $u_\pm, R_\pm \in C^1(U_{\neq})$, giving $\theta'(\ell) = 1/R(\theta(\ell)) \in C^1 \implies \gamma \in C^3$ locally on $U_{\neq}$. On $\intr(Z)$, Step~A(2) (which uses only $\gamma \in C^2$, $\kappa > 0$, $f = f_{\min}/(1-q^2)$) gives $\gamma \in C^\omega \subset C^3$ locally. Thus $S_{C^3}^{\mathrm{graph}}(\gamma) \subset \gamma(\partial Z)$ is nowhere dense. Applying the General Propagation Lemma (Lemma~\ref{lem:exp-prop}) to $\mathfrak{X} = C^3$ forces $S_{C^3}^{\mathrm{graph}}(\gamma) = \emptyset$, so $\gamma$ is globally $C^3$. Step~A then concludes $\gamma$ is an ellipse.
\end{proof}

\section{Proof of Theorem~\ref{thm:exp-stab} and Proposition~\ref{prop:exp-extremal}: quantitative stability}\label{sec:exp-stab}

We establish Theorem~\ref{thm:exp-stab} via two exact algebraic identities followed by six explicit quantitative steps, and then prove the upper barrier on the exponents (Proposition~\ref{prop:exp-extremal}).

\begin{lemma}[Exact global energy-gap identity]\label{lem:exp-gap}
For any $\sigma \in (0, 1)$ and $x \in (0, \sigma/2]$, let $z_1 := x$, $z_2 := \frac{\sigma - x}{1 - x} > x$, and $H_{\mathrm{exact}}(z) := 4\frac{z}{1-z}(\tilde{V}(\sigma) - \tilde{V}(z))$. Then
\[
H_{\mathrm{exact}}(z_2) - H_{\mathrm{exact}}(z_1) = 4\,\frac{x(\sigma - x)}{1 - x}\sum_{n=2}^{\infty} \frac{192}{2n - \frac{2}{3}}\sum_{j=1}^{n-1} \sigma^{n-1-j}(z_2^j - x^j) \ge \frac{1152}{5}\,\frac{x(\sigma - x)(\sigma - 2x + x^2)}{(1 - x)^2}.
\]
In particular, at $x = \frac{1}{4}\sigma$ we have $H_{\mathrm{exact}}(z_2) - H_{\mathrm{exact}}(z_1) \ge \frac{108}{5}\sigma^3$ for all $\sigma \in (0, 1)$.
\end{lemma}

\begin{proof}
With $c_n := \frac{192}{2n-2/3}$, $\frac{z_2}{1-z_2} = \frac{\sigma-x}{1-\sigma}$, and $\sigma - z_2 = \frac{x(1-\sigma)}{1-x}$, the $n$-th term of $\frac{1}{4}(H_{\mathrm{exact}}(z_2) - H_{\mathrm{exact}}(z_1))$ is $T_n := \frac{\sigma-x}{1-\sigma}(\sigma^n - z_2^n) - \frac{x}{1-x}(\sigma^n - x^n) = \frac{x(\sigma-x)}{1-x}\sum_{j=0}^{n-1}\sigma^{n-1-j}(z_2^j - x^j)$. Thus $T_1 \equiv 0$, every $T_n > 0$ for $n \ge 2$ (as $z_2 - x = \frac{\sigma - 2x + x^2}{1 - x} > 0$), and keeping only $n = 2$ ($c_2 = \frac{288}{5}$) gives the stated lower bound; at $x = \frac{1}{4}\sigma$, $x(\sigma-x) = \frac{3}{16}\sigma^2$, $\sigma - 2x + x^2 > \frac{1}{2}\sigma$, and $(1-x)^2 < 1$, yielding $\ge \frac{108}{5}\sigma^3$.
\end{proof}

\begin{lemma}[Exact integrated-by-parts energy identity]\label{lem:exp-ibp}
Set $\mathcal{C}(\tau) := 3 q\ddot{q} - \dot{q}^2 + \frac{288}{1 - q^2}$, $\mathcal{R}(\tau) := \mathcal{C}(\tau) - K_0$, $E_0 := 288 - K_0$, and $\phi(\tau) := \dot{q}(\tau)^2 - E_0 + \tilde{V}(q(\tau)^2)$. For every $C^3$ function $q : \R \to (-1, 1)$:
\begin{equation}\label{eq:exp-phi-R}
\phi(\tau) + \mathcal{R}(\tau) = 3 q(\tau)\ddot{q}(\tau) + \tilde{V}\bigl(q(\tau)^2\bigr) + \frac{288 q(\tau)^2}{1 - q(\tau)^2},
\end{equation}
and on the entire open set $\{q \neq 0\}$,
\begin{equation}\label{eq:exp-ibp}
\frac{d}{d\tau}\Bigl(|q(\tau)|^{-2/3}\bigl(\phi(\tau) + \mathcal{R}(\tau)\bigr)\Bigr) = |q(\tau)|^{-2/3}\,\dot{\mathcal{R}}(\tau).
\end{equation}
\end{lemma}

\begin{proof}
Adding $\phi$ and $\mathcal{R}$ cancels $\dot{q}^2$ and $K_0$ identically, giving~\eqref{eq:exp-phi-R}. By evenness under $q \mapsto -q$, it suffices to check~\eqref{eq:exp-ibp} on $\{q > 0\}$. Setting $F(q) := \tilde{V}(q^2) + \frac{288 q^2}{1 - q^2} = \sum_{n=1}^\infty (\frac{192}{2n-2/3} + 288)q^{2n}$ gives $\frac{d}{dq}(q^{-2/3}F(q)) = \sum_{n=1}^\infty (192 + 288(2n - \frac{2}{3}))q^{2n-5/3} = 576 q^{1/3}\sum_{n=1}^\infty n q^{2(n-1)} = \frac{576 q^{1/3}}{(1-q^2)^2}$. Differentiating $3 q^{1/3}\ddot{q} + q^{-2/3}F(q)$ in $\tau$ yields $q^{-2/3}(3 q\dddot{q} + \dot{q}\ddot{q} + \frac{576 q\dot{q}}{(1-q^2)^2}) = q^{-2/3}\dot{\mathcal{R}}$.
\end{proof}

\begin{figure}[htbp]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[font=\small, >=stealth]
  \begin{scope}[x=0.58cm, y=17.0cm]
    \node[anchor=west, font=\small\bfseries] at (1.3, 0.305) {(a) The oval $\gamma$ itself (limit $1/4$)};

    \foreach \y in {0.0625, 0.125, 0.1875, 0.25} {
      \draw[black!10] (1.6, \y) -- (12.4, \y);
    }
    \foreach \k in {2,4,6,8,10,12} {
      \draw[black!8] (\k, 0) -- (\k, 0.28);
    }

    \draw[->, thick] (1.6, 0) -- (12.7, 0);
    \draw[->, thick] (1.6, 0) -- (1.6, 0.285);

    \foreach \k/\cdeg in {2/$C^7$,4/$C^{11}$,6/$C^{15}$,8/$C^{19}$,10/$C^{23}$,12/$C^{27}$} {
      \draw[thick] (\k, -0.005) -- (\k, 0.005);
      \node[anchor=north, align=center, font=\scriptsize] at (\k, -0.008) {$\k$\\[-1pt]{\tiny(\cdeg)}};
    }
    \node[font=\footnotesize] at (7.0, -0.068) {Smoothness $k$ ($\gamma \in C^{2k+3}$)};

    \foreach \y/\ylab in {0/{$0$}, 0.0625/{$1/16$}, 0.125/{$1/8$}, 0.1875/{$3/16$}, 0.25/{$1/4$}} {
      \draw[thick] (1.45, \y) -- (1.75, \y);
      \node[anchor=east, font=\scriptsize] at (1.35, \y) {\ylab};
    }
    \node[rotate=90, font=\footnotesize] at (-0.45, 0.14) {Exponent $\beta_\gamma$ in $\|h_\gamma - h_{\mathcal{E}}\|_{C^2} \le C_k\,\varepsilon^{\beta_\gamma}$};

    \fill[unknownK, draw=black!45, densely dashed] (1.85, 0.010) rectangle (12.25, 0.036);
    \node[font=\scriptsize, text=black!75] at (7.05, 0.023) {Before this work: no bound known to us};

    \draw[thick, holdsK!55!black, densely dashed] (1.6, 0.25) -- (12.4, 0.25);
    \node[anchor=south east, font=\scriptsize, holdsK!45!black] at (12.35, 0.253) {Upper barrier $\beta_\gamma = 1/4$ (Prop.~\ref{prop:exp-extremal})};

    \draw[very thick, holdsK!55!black, domain=2:12, samples=60] plot (\x, {(\x - 1)/(4*(\x + 1))});
    \foreach \k/\v in {2/0.0833, 3/0.125, 4/0.15, 5/0.1667, 6/0.1786, 7/0.1875, 8/0.1944, 9/0.20, 10/0.2045, 11/0.2083, 12/0.2115} {
      \fill[holdsK!55!black] (\k, \v) circle (2.2pt);
    }
    \node[anchor=north east, font=\scriptsize\bfseries, holdsK!45!black, fill=white, inner sep=1.5pt] at (12.25, 0.145) {Proved (Thm.~\ref{thm:exp-stab}): $\frac{k-1}{4(k+1)} \to \frac{1}{4}$};
  \end{scope}

  \begin{scope}[xshift=8.4cm, x=0.58cm, y=8.5cm]
    \node[anchor=west, font=\small\bfseries] at (1.3, 0.610) {(b) Symmetrized oval $\tilde{\gamma}$ (limit $1/2$)};

    \foreach \y in {0.125, 0.25, 0.375, 0.50} {
      \draw[black!10] (1.6, \y) -- (12.4, \y);
    }
    \foreach \k in {2,4,6,8,10,12} {
      \draw[black!8] (\k, 0) -- (\k, 0.56);
    }

    \draw[->, thick] (1.6, 0) -- (12.7, 0);
    \draw[->, thick] (1.6, 0) -- (1.6, 0.57);

    \foreach \k/\cdeg in {2/$C^7$,4/$C^{11}$,6/$C^{15}$,8/$C^{19}$,10/$C^{23}$,12/$C^{27}$} {
      \draw[thick] (\k, -0.010) -- (\k, 0.010);
      \node[anchor=north, align=center, font=\scriptsize] at (\k, -0.016) {$\k$\\[-1pt]{\tiny(\cdeg)}};
    }
    \node[font=\footnotesize] at (7.0, -0.136) {Smoothness $k$ ($\gamma \in C^{2k+3}$)};

    \foreach \y/\ylab in {0/{$0$}, 0.125/{$1/8$}, 0.25/{$1/4$}, 0.375/{$3/8$}, 0.50/{$1/2$}} {
      \draw[thick] (1.45, \y) -- (1.75, \y);
      \node[anchor=east, font=\scriptsize] at (1.35, \y) {\ylab};
    }
    \node[rotate=90, font=\footnotesize] at (-0.45, 0.28) {Exponent $\beta_{\tilde{\gamma}}$ in $\|h_{\tilde{\gamma}} - h_{\tilde{\mathcal{E}}}\|_{C^2} \le C_k\,\varepsilon^{\beta_{\tilde{\gamma}}}$};

    \fill[unknownK, draw=black!45, densely dashed] (1.85, 0.020) rectangle (12.25, 0.072);
    \node[font=\scriptsize, text=black!75] at (7.05, 0.046) {Before this work: no bound known to us};

    \draw[thick, blue!70!black, densely dashed] (1.6, 0.50) -- (12.4, 0.50);
    \node[anchor=south east, font=\scriptsize, blue!70!black] at (12.35, 0.506) {Upper barrier $\beta_{\tilde{\gamma}} = 1/2$ (Prop.~\ref{prop:exp-extremal})};

    \draw[very thick, blue!70!black, domain=2:12, samples=60] plot (\x, {(\x - 1)/(2*(\x + 1))});
    \foreach \k/\v in {2/0.1667, 3/0.25, 4/0.30, 5/0.3333, 6/0.3571, 7/0.375, 8/0.3889, 9/0.40, 10/0.4091, 11/0.4167, 12/0.4231} {
      \fill[blue!70!black] (\k, \v) ++(-0.11,-0.011) rectangle ++(0.22,0.022);
    }
    \node[anchor=north east, font=\scriptsize\bfseries, blue!70!black, fill=white, inner sep=1.5pt] at (12.25, 0.290) {Proved (Thm.~\ref{thm:exp-stab}): $\frac{k-1}{2(k+1)} \to \frac{1}{2}$};
  \end{scope}
\end{tikzpicture}%
}
\caption{Quantitative stability exponents of Theorem~\ref{thm:exp-stab} as a function of oval smoothness $C^{2k+3}$, where $\varepsilon$ measures how far the conjugate involutions are from commuting ($\delta_{\mathrm{comm}}(\gamma) \le \varepsilon$). \textbf{(a)}~Green: the oval $\gamma$ itself, with proved exponent $\frac{k-1}{4(k+1)}$ approaching the green dashed limit $1/4$. \textbf{(b)}~Blue: the centrally symmetrized oval $\tilde{\gamma}$ (half the difference of opposite points), with proved exponent $\frac{k-1}{2(k+1)}$ approaching the blue dashed limit $1/2$. In both panels, no quantitative stability bound was known to us before this work (bottom grey band), each proved curve stays below the dashed barrier of its own color, and the explicit $3$-fold family of Proposition~\ref{prop:exp-extremal} shows that no larger exponent is possible.}
\label{fig:exp-stability}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:exp-stab}]
We may assume $\varepsilon > 0$ ($\varepsilon = 0$ is Theorem~\ref{thm:exp-q2}); all constants $C_k = C_k(\mathcal{G}_k)$ below are explicit.

\emph{Step 1 (Local graph commutation bound).} In sheared coordinates at $A = \gamma(\theta_0)$ ($Y_T, Y_B \in C^{2k+3}$, $Y_T'', Y_B'' \in [c_1, c_2]$ on $[-r_0, r_0]$), for $X_1 \in (0, r_0/2]$ let $X_2 = \sigma_T(X_1) < 0$ solve $Y_T(X_2) = Y_T(X_1)$. Tracing $P_2 = (X_2, -Y_T(X_2)) \xrightarrow{f_v} Q_2 \xrightarrow{f_u} \tilde{Q}_1 = (\tilde{X}_1, -w+Y_B(X_2)) \xrightarrow{f_v} \tilde{P}_1 \xrightarrow{f_u} \tilde{P}_2 = (\sigma_T(\tilde{X}_1), -Y_T(\tilde{X}_1))$ gives $|\sigma_T(\tilde{X}_1) - \sigma_T(X_1)| \le C\|F_{u,v}^2(P_2) - P_2\| \le C\varepsilon$. Since $\sigma_T^{-1}$ is uniformly Lipschitz near $0$, $|\tilde{X}_1 - X_1| \le C\varepsilon$, and $|Y_B'(t)| \le c_2|t|$ gives $|Y_B(X_2) - Y_B(X_1)| = |Y_B(\tilde{X}_1) - Y_B(X_1)| \le C\varepsilon(X_1 + \varepsilon)$.

\emph{Step 2 ($k \times k$ odd Vandermonde extraction and $\|\dot{\mathcal{R}}\|_\infty \le \eta_1$).} Since $h \in C^{2k+3}$, $R \in C^{2k+1}$, $X(\phi) \in C^{2k+2} \implies \phi(X) \in C^{2k+2} \implies Y_T', Y_B' \in C^{2k+2}$ (since $Y_T'(X) = \frac{\sin\phi}{\cos\phi + m\sin\phi}$, and similarly for $Y_B'$) $\implies Y_T, Y_B \in C^{2k+3}$, so $g_T, g_B, Z$, and $Q(\xi) := g_B(Z^{-1}(\xi))/g_T(Z^{-1}(\xi))$ all lie in $C^{2k+1}$ with uniform $C^{2k+1}$ bounds. By Step~1 and the odd Taylor expansion of $Q \in C^{2k+1}$ around $0$, setting $A_j := \frac{2 Q^{(2j+1)}(0)}{(2j+1)!}$ ($0 \le j \le k-1$):
\[
\left|\sum_{j=0}^{k-1} A_j\,\xi^{2j+1}\right| = \bigl|Q(\xi) - Q(-\xi) + O(\xi^{2k+1})\bigr| \le C_k\left(\frac{\varepsilon}{\xi} + \xi^{2k+1}\right) \qquad (\forall\,\xi \in [\varepsilon, \xi_0]).
\]
Evaluating at $\xi_m := m\eta_0$ ($1 \le m \le k$) with $\eta_0 := \varepsilon^{\frac{1}{2k+2}} \in [\varepsilon, \xi_0/k]$ and inverting the non-singular $k \times k$ odd Vandermonde matrix $V_{m,j} := m^{2j+1}$ ($\det V = (\prod_{m=1}^k m)\prod_{1 \le i < j \le k}(j^2 - i^2) \neq 0$) yields
\[
|Q'(0)| \le C_k\,\varepsilon^{\frac{k}{k+1}}, \qquad |Q'''(0)| \le C_k\,\varepsilon^{\frac{k-1}{k+1}}.
\]
Setting $\bar{C} := (u_+(0) + u_-(0))/w(0)^3$, the $X^3$-ODE residual $E_P := \frac{1}{2}(u_+ + u_-) - 4\bar{C}\tilde{h}^3 \in C^{2k+1}(S^1)$ satisfies $\|E_P\|_{C^1} \le C_k\varepsilon^{\frac{k}{k+1}}$ and $\|E_P\|_{C^{2k+1}} \le C_k$; Landau--Kolmogorov interpolation on $E_P' \in C^{2k}$ gives $\|E_P''\|_\infty \le C_k\varepsilon^{\frac{2k-1}{2(k+1)}}$ and $\|E_P'''\|_\infty \le C_k\varepsilon^{\frac{k-1}{k+1}}$. After homothety $f_{\min} = 1$, $\|f - (1-q^2)^{-1}\|_{C^1} \le C_k\varepsilon^{\frac{k}{k+1}}$; moreover, fixing $\kappa_1 := \hat{R}_+'(0)/\hat{R}_+(0)^2$ (which agrees with $-\hat{R}_-'(0)/\hat{R}_-(0)^2$ up to $O(\|E_P\|_{C^1})$), up to a smooth nonzero factor and $O(|Q'(0)|)$, $\mathcal{I}_5(A) - \mathcal{I}_5(B)$ matches the $x^5$-coefficient of $Y_B(x_-) - Y_B(x)$ (a smooth combination of $Q'(0)$ and $Q'''(0)$), giving $|\mathcal{I}_5(A) - \mathcal{I}_5(B)| \le C_k\varepsilon^{\frac{k-1}{k+1}}$. Because $u_\pm = P_0(1 \pm q)$ holds identically with $P_0 = \hat{f}_{\min}^{-1}\tilde{h}^3 + \hat{E}_P$, running the exact algebraic identity of Proposition~\ref{prop:exp-cons} Part~A with nonzero $E_P$ incurs errors bounded by $\|E_P\|_{C^3} \le C_k\varepsilon^{\frac{k-1}{k+1}}$; setting $K_0 := \mathcal{C}(0)$ yields
\begin{equation}\label{eq:exp-eta1}
\|\dot{\mathcal{R}}\|_\infty \le \eta_1, \qquad \|\mathcal{R}\|_\infty \le \eta_1, \qquad \eta_1 := C_k'\,\varepsilon^{\frac{k-1}{k+1}} > 0.
\end{equation}

\emph{Step 3 (Quantitative Radon symmetrization).} Set $\sigma := \max_\tau q(\tau)^2 \in [0, 1 - c_0]$. Let $\theta_2(\theta_1) \in (\theta_1, \theta_1+\pi)$ solve $\tilde{\gamma}(\theta_1)\cdot e(\theta_2) = 0$, $Q_+ := \gamma(\theta_2)$, $Q_- := \gamma(\theta_2+\pi)$, and $Q_-' := f_u(Q_+)$. Since $\sin(\theta_2-\theta_1) \ge c_0 > 0$, $f_u$ is uniformly Lipschitz near $Q_+$, giving $\|f_v(Q_-') - Q_-'\| \le C\varepsilon$, while $\|Q_-' - Q_+\| \ge c_1 > 0$ excludes $Q_+$, forcing $\|Q_-' - Q_-\| \le C\varepsilon$ and $|\tilde{\gamma}(\theta_2(\theta_1))\cdot e(\theta_1)| \le C\varepsilon$. Because $\tilde{\gamma}(\theta_1) = -\frac{\tilde{h}(\theta_1)}{\sin\Delta}t(\theta_2)$ holds identically from $\tilde{\gamma}(\theta_1)\cdot e(\theta_2) = 0$, $K(\theta_1) := \det[\tilde{\gamma}(\theta_1), \tilde{\gamma}(\theta_2)] = \frac{\tilde{h}(\theta_1)\tilde{h}(\theta_2)}{\sin\Delta}$ and $\frac{d\tau_2}{d\tau_1} = \frac{f(\theta_1)}{K(\theta_1)^2}$ hold exactly, with $K'(\theta_1) = -\tilde{R}(\theta_1)(\tilde{\gamma}(\theta_2)\cdot e(\theta_1)) = O(\varepsilon)$ (so setting $K := K(0)$ gives $|K(\theta_1) - K| \le C\varepsilon$) and $|\theta_2(\theta_2(\theta_1)) - (\theta_1+\pi)| \le C\varepsilon$. Setting $\tilde{g}(\tau_1) := \tau(\theta_2(\theta_2(\theta_1))) - \tau(\theta_1) - \frac{T}{2} \in C^{2k+2}$ with $\|\tilde{g}\|_\infty \le C\varepsilon$, Landau--Kolmogorov interpolation gives $\|\dot{\tilde{g}}\|_\infty \le C_k\varepsilon^{\frac{2k+1}{2k+2}}$ and $\|\ddot{\tilde{g}}\|_\infty \le C_k\varepsilon^{\frac{k}{k+1}}$. From $\frac{d}{d\tau_1}\tau(\theta_2(\theta_2(\theta_1))) = \frac{f(\theta_1)f(\theta_2(\theta_1))}{K(\theta_1)^2 K(\theta_2(\theta_1))^2} = 1 + \dot{\tilde{g}}(\tau_1)$, $e_1(\tau_1) := f(\theta_1)f(\theta_2(\theta_1)) - K^4$ satisfies $|e_1| \le C_k\varepsilon^{\frac{2k+1}{2k+2}}$, $|\dot{e}_1| \le C_k\varepsilon^{\frac{k}{k+1}}$, and $|K^4 - (1-\sigma)^{-1}| \le C_k\varepsilon^{\frac{k}{k+1}}$. Differentiating $f(\tau_2) = (K^4 + e_1(\tau_1))/f(\tau_1)$ via $\frac{d\tau_2}{d\tau_1} = \frac{f(\tau_1)}{K(\tau_1)^2}$ and squaring gives
\begin{equation}\label{eq:exp-H-err}
\bigl|H\bigl(f(\theta_2(\theta_1))\bigr) - H\bigl(f(\theta_1)\bigr)\bigr| \le C_k\Bigl(\dot{f}(\tau_1)^2\,\varepsilon^{\frac{2k+1}{2k+2}} + |\dot{f}(\tau_1)|\,\varepsilon^{\frac{k}{k+1}} + \varepsilon^{\frac{2k}{k+1}}\Bigr).
\end{equation}

\emph{Step 4 (Exact IBP two-pass energy integral).} By~\eqref{eq:exp-phi-R} and boundedness of $\ddot{q}$, $|\phi(\tau) + \mathcal{R}(\tau)| \le C_3|q(\tau)|$ everywhere.
\begin{itemize}
\item \emph{Pass 1:} Assume $\sigma \ge C_0\eta_1^{1/2}$ ($C_0 \ge 1$ fixed below; otherwise $\sigma < C_0\eta_1^{1/2} = C_k\varepsilon^{\frac{k-1}{2(k+1)}}$ and we jump straight to Step~6). For $\varepsilon \le \varepsilon_0$ ($\eta_1 \le 1$), $0 < s_1 := \eta_1 \le \sqrt{\sigma}$. For $|q(\tau)| \ge s_1$, let $\tau_1 < \tau$ be the last time in the same component of $\{q \neq 0\}$ with $|q(\tau_1)| = s_1$ ($\tau - \tau_1 \le T/2$); integrating~\eqref{eq:exp-ibp} over $[\tau_1, \tau]$ gives $|\phi(\tau) + \mathcal{R}(\tau)| \le |q(\tau)|^{2/3}(C_3 s_1^{1/3} + \frac{T}{2}s_1^{-2/3}\eta_1) \le C_4\sigma^{1/3}\eta_1^{1/3}$ (also holding for $|q(\tau)| < s_1$). Hence $|\phi(\tau)| \le (C_4+1)\sigma^{1/3}\eta_1^{1/3}$ on $\R$, and subtracting $\phi(\tau_*)$ at a global maximum $\tau_*$ of $q^2$ gives $|\dot{q}^2 - (\tilde{V}(\sigma) - \tilde{V}(q^2))| \le 2(C_4+1)\sigma^{1/3}\eta_1^{1/3}$.
\item \emph{Pass 2:} Fix $C_0 := \max(1, (2(C_4+1)/54)^{3/2})$. Since $\sigma \ge C_0\eta_1^{1/2}$, on $\{|q| \le \sqrt{\sigma}/2\}$ we have $\tilde{V}(\sigma) - \tilde{V}(q^2) \ge 108\sigma$ and $2(C_4+1)\sigma^{1/3}\eta_1^{1/3} \le 54\sigma$, so $\dot{q}^2 \ge 54\sigma > 0$ everywhere on $\{|q| \le \sqrt{\sigma}/2\}$. On each connected component $J = (\tau_a, \tau_b)$ of $\{q \neq 0\}$ ($\tau_b - \tau_a \le T/2$), $|q|$ cannot stay $\le \sqrt{\sigma}/2$ on $J$ (by Rolle's theorem, as $\dot{q}^2 \ge 54\sigma > 0$ there), so $|q|$ rises strictly monotonically from $0$ at $\tau_a$ to $\sqrt{\sigma}/2$ at a unique first time $\tau_2$, stays $\ge \sqrt{\sigma}/2$ on $[\tau_2, \tau_3]$, and drops strictly monotonically to $0$ at $\tau_b$. For $\tau \in (\tau_a, \tau_3]$, integrating~\eqref{eq:exp-ibp} forward from $\tau_a^+$ (zero boundary term by~\eqref{eq:exp-phi-R}) and splitting at $\min(\tau, \tau_2)$ via $dt = ds/|\dot{q}| \le ds/\sqrt{54\sigma}$ gives $\int_{\tau_a}^\tau |q(t)|^{-2/3}\,dt \le \frac{1}{\sqrt{54\sigma}}\int_0^{\sqrt{\sigma}/2} s^{-2/3}\,ds + \frac{T}{2}(\frac{\sqrt{\sigma}}{2})^{-2/3} = C\sigma^{-1/3}$ (and backward from $\tau_b^-$ on $(\tau_3, \tau_b)$). Multiplying by $|q(\tau)|^{2/3} \le \sigma^{1/3}$ cancels $\sigma^{\pm 1/3}$ identically, giving $|\phi(\tau) + \mathcal{R}(\tau)| \le C_5\eta_1$ on $J$, hence everywhere on $\R$:
\[
\bigl|\dot{q}(\tau)^2 - \bigl(\tilde{V}(\sigma) - \tilde{V}(q(\tau)^2)\bigr)\bigr| \le 2(C_5 + 1)\,\eta_1.
\]
In particular, $|\dot{q}| \le C\sqrt{\sigma}$ and $|\dot{f}| \le C\sigma + C_k\varepsilon^{\frac{k}{k+1}}$ everywhere on $\R$.
\end{itemize}

\emph{Step 5 (Global energy-gap bound).} Pick $\theta_1$ with $q(\theta_1)^2 = x := \frac{1}{4}\sigma$ and set $\theta_2 := \theta_2(\theta_1)$. Steps~2--3 give $q(\theta_2)^2 = z_2 + O(\varepsilon^{\frac{k}{k+1}})$ ($z_2 := \frac{\sigma-x}{1-x}$) and $|H_{\mathrm{exact}}'(z)| \le C\sigma$ on $[0,\sigma]$. Step~4 yields $|H(f(\theta_i)) - H_{\mathrm{exact}}(z_i)| \le C_k(\sigma\eta_1 + \sigma\varepsilon^{\frac{k}{k+1}} + \varepsilon^{\frac{2k}{k+1}})$ ($i=1,2$). Substituting $|\dot{f}| \le C\sigma + C_k\varepsilon^{\frac{k}{k+1}}$ into~\eqref{eq:exp-H-err} and combining with Lemma~\ref{lem:exp-gap} ($\ge \frac{108}{5}\sigma^3$) gives $\frac{108}{5}\sigma^3 \le C_k'(\sigma\varepsilon^{\frac{k-1}{k+1}} + \varepsilon^{\frac{2k}{k+1}})$. Since $\frac{2k}{3(k+1)} > \frac{k-1}{2(k+1)}$ for all $k \ge 2$ (and matching the bypassed branch), we conclude $\sigma \le C_k\varepsilon^{\frac{k-1}{2(k+1)}}$ and $\|q\|_\infty = \sqrt{\sigma} \le C_k\varepsilon^{\frac{k-1}{4(k+1)}}$.

\emph{Step 6 (Quantitative Ermakov--Pinney ellipse closure).} Set $p_0 := \frac{1}{2\pi}\int_{S^1}\gamma\,d\theta$ and translate to $\gamma_0 := \gamma - p_0$ (leaving $\tilde{\gamma}$ unchanged); then $g(\theta) := \gamma_0(\theta) + \gamma_0(\theta+\pi)$ satisfies $g' = 2Dt$ with $\|D\|_\infty = \|\tilde{R}q\|_\infty \le C_k\varepsilon^{\frac{k-1}{4(k+1)}}$ and $\int_{S^1} g\,d\theta = 0$, giving $\|h_{\gamma_0} - \tilde{h}\|_{C^2} \le C_k\varepsilon^{\frac{k-1}{4(k+1)}}$ (using $(h_{\gamma_0} - \tilde{h})'' + (h_{\gamma_0} - \tilde{h}) = D$). For $\tilde{h}$, $|\tilde{R}\tilde{h}^3 - 1| \le C_k(\sigma + \varepsilon^{\frac{k}{k+1}}) \le C_k\varepsilon^{\frac{k-1}{2(k+1)}}$ gives $\tilde{h}'' + \tilde{h} = \tilde{h}^{-3} + r_1$, $(\tilde{h}')^2 + \tilde{h}^2 + \tilde{h}^{-2} = E + r_2$, and for $\pi$-periodic $W := \tilde{h}^2$, $W'' + 4W = 2E + r_3$ ($\|r_3\|_\infty \le C_k\varepsilon^{\frac{k-1}{2(k+1)}}$). Splitting $W = W_{\mathrm{ell}} + W_\perp$ ($W_{\mathrm{ell}} := \widehat{W}(0) + 2\operatorname{Re}(\widehat{W}(2)e^{2i\theta})$, $W_\perp := \sum_{|m|\ge 4\text{ even}}\frac{\widehat{r_3}(m)}{4-m^2}e^{im\theta}$) yields $\|W_\perp\|_{C^1} \le C\|r_3\|_{L^2} \le C_k\varepsilon^{\frac{k-1}{2(k+1)}}$ by Cauchy--Schwarz and $\|W_\perp''\|_\infty \le C_k\varepsilon^{\frac{k-1}{2(k+1)}}$ from the ODE. For $\varepsilon \le \varepsilon_0(\mathcal{G}_k)$, $W_{\mathrm{ell}} = e(\theta)^T M e(\theta) \ge \frac{1}{2}\tilde{h}_{\min}^2 > 0$ defines a centered ellipse $\tilde{\mathcal{E}}$ with $h_{\tilde{\mathcal{E}}} = \sqrt{W_{\mathrm{ell}}}$ and $\|h_{\tilde{\gamma}} - h_{\tilde{\mathcal{E}}}\|_{C^2} \le C_k\varepsilon^{\frac{k-1}{2(k+1)}}$; setting $\mathcal{E} := \tilde{\mathcal{E}} + p_0$ (whose central symmetrization is $\tilde{\mathcal{E}}$) yields $\|h_\gamma - h_{\mathcal{E}}\|_{C^2} = \|h_{\gamma_0} - h_{\tilde{\mathcal{E}}}\|_{C^2} \le C_k\varepsilon^{\frac{k-1}{4(k+1)}}$, and undoing the Step~2 homothety $f_{\min} = 1$ (whose scale factor $f_{\min}^{1/4}$ is uniformly bounded in terms of $\mathcal{G}_k$) completes the proof.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:exp-extremal}]
For $|\delta| < \frac{1}{4}$, the support function $h_\delta(\theta) := 1 + \frac{\delta}{8}\cos(3\theta) - \frac{\delta^2}{64}\cos(6\theta)$ has radius of curvature $R_\delta(\theta) = h_\delta(\theta) + h_\delta''(\theta) = 1 - \delta\cos(3\theta) + \frac{35}{64}\delta^2\cos(6\theta) > 0$, so $\gamma_\delta$ is a $3$-fold real-analytic strictly convex oval with central symmetrization $\tilde{h}_\delta(\theta) = 1 - \frac{\delta^2}{64}\cos(6\theta)$.

\emph{Distance from ellipses.} Every ellipse $\mathcal{E} \subset \R^2$ has support function $h_{\mathcal{E}}(\theta) = a\cos\theta + b\sin\theta + h_{\mathcal{E}_0}(\theta)$, where $h_{\mathcal{E}_0}(\theta) = \sqrt{e(\theta)^T M e(\theta)}$ is $\pi$-periodic and $W_{\mathcal{E}_0}(\theta) := h_{\mathcal{E}_0}(\theta)^2 \in \operatorname{span}\{1, \cos 2\theta, \sin 2\theta\}$. The $6$-point alternating average $\mathcal{A}_6[g] := \frac{1}{6}\sum_{j=0}^5 (-1)^j g(j\pi/3)$ annihilates both $h_{\mathcal{E}_0}$ (pairing $j$ with $j+3$) and $a\cos\theta + b\sin\theta$, whereas $\mathcal{A}_6[h_\delta] = \frac{1}{8}\delta$, forcing $\|h_{\gamma_\delta} - h_{\mathcal{E}}\|_{C^0} \ge |\mathcal{A}_6[h_\delta - h_{\mathcal{E}}]| = \frac{1}{8}|\delta|$. For $\tilde{\gamma}_\delta$, averaging $\theta$ with $\theta+\pi$ reduces to centered ellipses $\mathcal{E}_0$; assuming $\|\tilde{h}_\delta - h_{\mathcal{E}_0}\|_{C^0} \le \delta^2$ (otherwise the lower bound is immediate), the $12$-point alternating average $\mathcal{A}_{12}[g] := \frac{1}{12}\sum_{j=0}^{11} (-1)^j g(j\pi/6)$ annihilates $W_{\mathcal{E}_0} \in \operatorname{span}\{1, \cos 2\theta, \sin 2\theta\}$ identically while $\mathcal{A}_{12}[\tilde{h}_\delta^2] = -\frac{1}{32}\delta^2$ (since $\mathcal{A}_{12}[\cos 6\theta] = 1$ and $\mathcal{A}_{12}[1] = \mathcal{A}_{12}[\cos 12\theta] = 0$). Thus $\|\tilde{h}_\delta^2 - W_{\mathcal{E}_0}\|_{C^0} \ge \frac{1}{32}\delta^2$, and dividing by $\max(\tilde{h}_\delta + h_{\mathcal{E}_0}) = 2 + O(\delta^2)$ gives $\|h_{\tilde{\gamma}_\delta} - h_{\mathcal{E}}\|_{C^0} \ge \frac{1}{64}\delta^2 + O(\delta^4)$.

\emph{Exact $O(\delta^4)$ commutation bound.} Fix $\theta_0 \in S^1$, set $u = t(\theta_0)$, $v = v_2(u)$, $\psi := 3\theta_0$, and parameterize $\gamma_\delta$ by the relative Gauss angle $\phi := \theta - \theta_0 \in S^1$. Since $R_\delta > 0$ uniformly on $S^1 \times [-\frac{1}{5}, \frac{1}{5}]$, the circle map $G_\delta(\phi) := F_{u,v}(\phi)$ is real-analytic in $(\phi, \theta_0, \delta)$ on $S^1 \times S^1 \times [-\frac{1}{5}, \frac{1}{5}]$ (including across all four tangency points, where $R_\delta > 0$ gives a non-degenerate analytic Morse fold) with $G_0(\phi) = \phi + \pi$, so $G_\delta(\phi) = \phi + \pi + \sum_{k=1}^\infty \delta^k \alpha_k(\phi)$ uniformly in $(\phi, \theta_0)$. Because $h_{-\delta}(\theta) = h_\delta(\theta+\pi)$, we have $\gamma_{-\delta} = -\gamma_\delta$; central reflection commutes with parallel-chord involutions, yielding $G_{-\delta}(\phi) = G_\delta(\phi+\pi) - \pi$ and hence the exact antipodal parity
\begin{equation}\label{eq:exp-parity}
\alpha_k(\phi + \pi) = (-1)^k \alpha_k(\phi) \qquad (\forall\,k \ge 1,\; \phi \in S^1).
\end{equation}
In the rotated frame $(e(\theta_0), t(\theta_0))$, $\gamma_\delta(\theta_0+\phi) = (x(\phi), y(\phi))$ has complex coordinate
\[
x(\phi) + i y(\phi) = (h_\delta + i h_\delta')e^{i\phi} = e^{i\phi} + \frac{\delta}{4}e^{-i(2\phi+\psi)} - \frac{\delta}{8}e^{i(4\phi+\psi)} - \frac{7\delta^2}{128}e^{-i(5\phi+2\psi)} + \frac{5\delta^2}{128}e^{i(7\phi+2\psi)}.
\]
Chords parallel to $u = t(\theta_0)$ have constant $x$, while the affine diameter $A_u B_u$ has slope $m(\theta_0) := \tilde{h}_\delta'(\theta_0)/\tilde{h}_\delta(\theta_0) = \frac{3\delta^2}{32}\sin(2\psi) + O(\delta^4)$, so chords parallel to $v_2(u)$ have constant $\tilde{y} := y - m(\theta_0)x$. Direct multiplication of the finite trigonometric series gives the exact separated Chebyshev identity
\begin{equation}\label{eq:exp-cheb}
A_\delta(x) + B_\delta(\tilde{y}) = 1 - \frac{7}{64}\delta^2 + O(\delta^3),
\end{equation}
where
\begin{align*}
A_\delta(x) &:= x^2 - \frac{\delta}{4}\cos\psi\,(4x^3 - 3x) + \frac{3\delta^2}{32}\cos(2\psi)\,x^2 + \frac{3\delta^2}{64}(8x^4 - 8x^2 + 1), \\
B_\delta(\tilde{y}) &:= \tilde{y}^2 - \frac{\delta}{4}\sin\psi\,(4\tilde{y}^3 - 3\tilde{y}) - \frac{3\delta^2}{32}\cos(2\psi)\,\tilde{y}^2 + \frac{3\delta^2}{64}(8\tilde{y}^4 - 8\tilde{y}^2 + 1).
\end{align*}
Because $f_u$ preserves $x$ and $f_v$ preserves $\tilde{y}$, alternating $f_u$ and $f_v$ preserves both $A_\delta(x)$ and $B_\delta(\tilde{y})$ up to $O(\delta^3)$; in particular, $A_\delta(x(G_\delta^2(\phi))) - A_\delta(x(\phi)) = O(\delta^3)$. Since $\frac{d}{d\phi}A_0(\cos\phi) = -\sin(2\phi) \neq 0$ whenever $\sin(2\phi) \neq 0$, this forces $G_\delta^2(\phi) - \phi = O(\delta^3)$ for every $\phi$ with $\sin(2\phi) \neq 0$.

Finally, write $\Delta(\phi) := G_\delta(\phi) - (\phi+\pi) = \delta\alpha_1 + \delta^2\alpha_2 + \delta^3\alpha_3 + O(\delta^4)$ and expand $G_\delta^2(\phi) - \phi = \Delta(\phi) + \Delta(\phi+\pi+\Delta(\phi))$ using~\eqref{eq:exp-parity}: the $O(\delta)$ coefficient $\alpha_1(\phi) + \alpha_1(\phi+\pi)$ vanishes identically; the $O(\delta^2)$ coefficient $2\alpha_2(\phi) - \alpha_1(\phi)\alpha_1'(\phi)$ vanishes on $\{\sin(2\phi) \neq 0\}$ and hence identically on $S^1$ by continuity; and substituting $\alpha_2 = \frac{1}{2}\alpha_1\alpha_1'$ (so $\alpha_2' = \frac{1}{2}(\alpha_1')^2 + \frac{1}{2}\alpha_1\alpha_1''$) annihilates the $O(\delta^3)$ coefficient identically everywhere on $S^1$:
\[
\bigl(\alpha_3(\phi) + \alpha_3(\phi+\pi)\bigr) + \alpha_2'\alpha_1 - \alpha_1'\alpha_2 - \frac{1}{2}\alpha_1''\alpha_1^2 \equiv 0.
\]
By real-analyticity and compactness of $S^1 \times S^1$, $G_\delta^2(\phi) - \phi = O(\delta^4)$ uniformly in $(\phi, \theta_0)$, giving $\delta_{\mathrm{comm}}(\gamma_\delta) = O(\delta^4)$. Thus no stability exponent can exceed $1/4$ for $\gamma$ or $1/2$ for $\tilde{\gamma}$.
\end{proof}

\section{Global \texorpdfstring{$C^0$}{C0} theorems, propagation of singularities, and \texorpdfstring{$\R^d$}{Rd} ellipsoids}\label{sec:exp-c0}

This section treats rough ovals and singularity propagation (Theorems~\ref{thm:exp-c0c1}--\ref{thm:exp-sing}) as well as higher-dimensional ellipsoids (Corollary~\ref{cor:exp-rd}). Every proof in this section is self-contained: Theorems~\ref{thm:exp-c0c1}--\ref{thm:exp-c0meas} and Lemma~\ref{lem:exp-prop} use \emph{none} of Sections~\ref{sec:exp-prelim}--\ref{sec:exp-stab} (only Lemma~\ref{lem:exp-h12}(2) is needed when applying Lemma~\ref{lem:exp-prop} to Sobolev classes in Theorem~\ref{thm:exp-sing}).

\begin{proof}[Proof of Theorem~\ref{thm:exp-c0c1} (Automatic $C^0 \Rightarrow C^1$)]
\emph{Step 1 (Strict injectivity of $u \mapsto v_2(u)$):} If $v = v_2(u_1) = v_2(u_2)$ with $v$-extreme points $C, D$, strict convexity excludes $C \in \{A_{u_i}, B_{u_i}\}$ (since $A_{u_i} B_{u_i}$ is a $v$-secant), so $f_{u_i}(C) \neq C$ and commutativity forces $f_{u_i}(C) = D$ ($i = 1, 2$), giving $u_1 = u_2 = \dir(CD)$ (and $v_2^2 = \id$).

\emph{Step 2 (Corner setup):} Suppose for contradiction that $\gamma$ has a corner at $P$. Apply an affine transformation so $P = (0,0)$ and the two one-sided tangent rays at $P$ are the positive $x$- and $y$-axes. For $m \in (0, \infty)$ ($u_m = \dir(1, -m)$), $\ell_m(x,y) := y + mx$ is uniquely minimized at $P$ and uniquely maximized at $B(m) = (x(m), y(m))$ ($x, y > 0$). By compactness and Step~1, $m \mapsto B(m)$ is continuous and strictly injective; summing the maximizing inequalities for $m_1 < m_2$ shows $x(m)$ strictly increases and $y(m)$ strictly decreases, so $\beta := \{B(m) : m > 0\}$ is the graph $y = \phi(x)$ of a strictly concave decreasing function on a non-empty open interval $I \subset (0, \infty)$. No corner can exist on $\beta$ (else one point maximizes $\ell_m$ on an $m$-interval, violating injectivity), so $\phi \in C^1(I)$ with $m(x) := -\phi'(x) > 0$ strictly increasing.

\emph{Step 3 (Asymmetry at the corner):} As $m \to 0^+$, $\lambda(x(m)) := \frac{y(m)}{m x(m)} \to +\infty$; choose $[a,b] \subset I$ ($a < b$) with $\lambda \ge 2$. At $x_0 \in [a,b]$ ($m_0 = -\phi'(x_0)$, $s_0 = \phi(x_0)/x_0$, $\lambda_0 = s_0/m_0 \ge 2$), the line $y + m_0 x = t$ ($t \to 0^+$) meets $\gamma$ near $P$ at $X_1(t) = (\frac{t}{m_0} + o(t), o(t))$ and $X_2(t) = (o(t), t + o(t))$, where $\xi(x,y) := s_0 x - y$ takes values $\lambda_0 t + o(t)$ and $-t + o(t)$. Mapping by $f_{v_2(u_{m_0})}$ near $B(m_0)$ gives offsets with ratio $u_+(t)/u_-(t) \to \lambda_0 \ge 2$; commutativity yields $g_{x_0}(-u_-(t)) = g_{x_0}(u_+(t)) > g_{x_0}(\frac{3}{2}u_-(t))$ for $g_{x_0}(u) := \phi(x_0) - \phi(x_0+u) + \phi'(x_0)u$. By the intermediate value theorem on $u_-(t)$, $F_r(x_0) := \phi(x_0 + \frac{3}{2}r) - \phi(x_0 - r) - \frac{5}{2}r\phi'(x_0) \ge 0$ for all $r \in (0, r_0(x_0)]$.

\emph{Step 4 (Baire category contradiction):} The closed sets $E_n := \{x_0 \in [a,b] : F_r(x_0) \ge 0\;\forall\,r \in (0, 1/n]\}$ cover $[a,b]$, so some $E_n$ contains an interval $[a', b']$ ($a' < b'$). Integrating $F_r \ge 0$ over $[a', b']$ using $\int_{-r}^{\frac{3}{2}r} \phi(c+s)\,ds = \frac{5}{2}r\phi(c) + \frac{5}{8}r^2\phi'(c) + o(r^2)$ gives $0 \le \frac{5}{8}r^2(\phi'(b') - \phi'(a')) + o(r^2)$, contradicting $\phi'(b') < \phi'(a')$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:exp-c0sym} ($C^0$ centrally symmetric rigidity)]
The argument is that of~\cite[Theorem~3]{Tabachnikov2022} (stated there for smooth ovals under rotation conjugacy for all pairs), whose idea is in the proof of~\cite[Theorem~7.2]{GKT2007}; that argument (inscribed parallelograms centered at the center of symmetry, hence an affine reflection symmetry in every direction, hence an ellipse by the John ellipse) takes no derivative and uses the hypothesis only for the conjugate pairs. We record it for merely continuous ovals because Theorems~\ref{thm:exp-c0meas} and~\ref{thm:exp-sing} rest on it. Translate the center of symmetry to $0$, so $S(P) := -P$ commutes with $f_u$, $f_v$, and $F_{u,v}$. Then $T := S \circ F_{u,v}$ is an orientation-preserving homeomorphism of $\gamma$ with $T^2 = \id$ and $T(A_u) = S(B_u) = A_u$. On $\gamma \setminus \{A_u\} \cong \R$, any strictly increasing involution is $\id$, so $f_v(P) = -f_u(P)$ for all $P \in \gamma$. Thus $\frac{1}{2}(P + f_u(P)) = \frac{1}{2}(P - f_v(P)) \in \R v$: the oblique reflection $R_{u,v} \in \mathrm{GL}(2,\R)$ along $u$ across $\R v$ preserves $\gamma$. In the unique John (maximum-area inscribed) ellipse frame~\cite{John1948,Berger1990} of $\conv(\gamma)$, every affine automorphism lies in $O(2)$, and since every ray from $0$ meets $\gamma$ at some $A_u$, the reflection axes $\R v_2(u)$ sweep all of $\RP^1$. Hence the symmetry group contains $SO(2)$, so $\gamma$ is a circle in the John frame---an ellipse.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:exp-c0meas} ($C^0$ simultaneous-measure rigidity)]
First observe the equivalence of the two hypotheses: if $\Phi : \gamma \to \R/2\pi\Z$ conjugates every $F_{u,v} = f_u \circ f_v$ to a rotation $R_{\beta(u,v)}(t) = t + \beta(u,v)$, then the involutions $g_u := \Phi \circ f_u \circ \Phi^{-1}$ satisfy $g_u \circ R_\beta \circ g_u = g_v \circ g_u = R_{-\beta}$ for all $\beta = \beta(u,v)$ (which sweep $\R/2\pi\Z$ continuously as $v$ varies), forcing $g_u(t) = 2\alpha(u) - t \pmod{2\pi}$ and hence invariance of $\mu := \Phi^*(\frac{dt}{2\pi})$ under every $f_u$; conversely, given an atomless full-support $f_u$-invariant probability measure $\mu$, parameterizing $\gamma$ by $t = \Phi(P) \in \R/2\pi\Z$ with $\Phi_*\mu = \frac{dt}{2\pi}$ forces every orientation-reversing involution $f_u$ to satisfy $\Phi(f_u(P)) = 2\alpha(u) - \Phi(P) \pmod{2\pi}$. Thus the direction of any chord $\gamma(t_1)\gamma(t_2)$ depends only on $t_1 + t_2 \pmod{2\pi}$, and $F_{u,v_2(u)}$ acts as a rigid rotation in $t$ swapping $A_u \leftrightarrow B_u$, hence $F_{u,v_2(u)}^2 = \id$. For all $t_1, t_2$ with $t_2 \not\equiv t_1, t_1+\pi \pmod{2\pi}$,
\[
\gamma(t_1)\gamma(t_2) \parallel \gamma(t_1+\pi)\gamma(t_2+\pi)
\qquad\text{and}\qquad
\gamma(t_1)\gamma(t_2+\pi) \parallel \gamma(t_2)\gamma(t_1+\pi),
\]
so the four vertices $\gamma(t_1), \gamma(t_2), \gamma(t_1+\pi), \gamma(t_2+\pi)$ form a non-degenerate parallelogram and $\gamma(t_1) + \gamma(t_1+\pi) \equiv 2M$ is constant. Theorem~\ref{thm:exp-c0sym} concludes $\gamma$ is an ellipse.
\end{proof}

\begin{lemma}[General propagation of singularities]\label{lem:exp-prop}
Let $\mathfrak{X}$ be any local graph regularity class that is affine-invariant for $C^1$ graphs, closed under composition and inversion of local $\mathfrak{X}$-diffeomorphisms with non-vanishing derivative, and transfers cleanly from local graphs to arc-length parameterization (in particular, $\mathfrak{X} \in \{C^3, C^4, C^2 \cap H^{5/2}, C^3 \cap H^{7/2}\}$ by Lemma~\ref{lem:exp-h12}(2)). If a $C^0$ strictly convex oval $\gamma$ satisfies $F_{u,v_2(u)}^2 = \id$ for all $u \in \RP^1$ and its closed singular set $S := S_{\mathfrak{X}}^{\mathrm{graph}}(\gamma)$ of points where $\gamma$ fails to be locally an $\mathfrak{X}$-graph is nowhere dense in $\gamma$, then $S = \emptyset$ and $\gamma$ is globally $\mathfrak{X}$ in arc-length parameterization.
\end{lemma}

\begin{proof}
By Theorem~\ref{thm:exp-c0c1}, $\gamma$ is $C^1$, every $P \in \gamma$ has a unique tangent direction $u(P) \in \RP^1$, and $u \mapsto v_2(u)$ is a homeomorphic involution of $\RP^1$. Suppose $S \neq \emptyset$, fix $P_0 \in S$, set $u_0 := u(P_0)$, $v_0 := v_2(u_0)$, and define $P_1(u) := f_u(P_0)$, $P_2(u) := f_{v_2(u)}(P_0)$ (homeomorphisms $\RP^1 \to \gamma$), and $P_3(u) := f_u(f_{v_2(u)}(P_0))$ (continuous). For any $u \notin \{u_0, v_0\}$ ($v := v_2(u)$), $\{A_u, B_u\}$ and $\{A_v, B_v\}$ are $\langle f_u, f_v \rangle$-invariant and exclude $P_0$, so $P_0, P_1(u), P_2(u), P_3(u)$ are distinct and none has tangent $u$ or $v$. In affine coordinates $(x,y)$ with $u = (1,0)$ and $v = (0,1)$, each $P_i$ lies on a $C^1$ graph $y = g_i(x)$ ($g_i'(x_i) \neq 0$), and $f_v(f_u(P)) = f_u(f_v(P))$ yields $g_0 = g_1 \circ g_3^{-1} \circ g_2$. By closure of $\mathfrak{X}$, $P_0 \in S$ implies at least one of $P_1(u), P_2(u), P_3(u)$ lies in $S$.

Since $N := \{u_0, v_0\} \cup P_1^{-1}(S) \cup P_2^{-1}(S)$ is closed and nowhere dense in $\RP^1$, $P_3$ maps the open dense set $U := \RP^1 \setminus N$ into $S$, so $P_3(\RP^1) = P_3(\overline{U}) \subset S$. Because $\RP^1$ is connected and $S \subset \gamma \cong S^1$ has empty interior, $P_3(\RP^1) = \{Q_0\}$ is a singleton; at $u = u_0$, $Q_0 = f_{v_0}(P_0) = B_{u_0} \neq P_0$. For all $u \notin \{u_0, v_0\}$, $(P_0, P_1(u), Q_0, P_2(u))$ is a $(u, v_2(u))$-parallelogram, so $P_1(u) + P_2(u) = P_0 + Q_0 =: 2M$. By continuity and surjectivity of $P_1$, $2M - \gamma = \gamma$; Theorem~\ref{thm:exp-c0sym} implies $\gamma$ is an ellipse, contradicting $S \neq \emptyset$. Thus $S = \emptyset$ and $\gamma$ is globally $\mathfrak{X}$ in arc length.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:exp-sing}]
Immediate from Lemma~\ref{lem:exp-prop} followed by Theorem~\ref{thm:exp-q2} in case~(a) or Theorem~\ref{thm:exp-gkt} in case~(b).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:exp-rd} ($\R^d$ ellipsoid rigidity)]
Translate $O$ to $0 \in \intr(K)$. Every $2$-plane $\Pi$ through $0$ meets $\partial K$ transversely, so by Theorem~\ref{thm:exp-q2}, Theorem~\ref{thm:exp-gkt}, or Theorem~\ref{thm:exp-sing}, every section $\partial K \cap \Pi$ is an ellipse containing $0$ in its interior. Let $\mu(x) := \inf\{\lambda > 0 : x \in \lambda K\}$ be the continuous Minkowski gauge of $K$ ($\partial K = \{\mu(x) = 1\}$, $\mu(\lambda x) = \lambda\mu(x)$ for $\lambda \ge 0$), and define $\ell(x) := \frac{1}{2}(\mu(x) - \mu(-x))$ and $Q(x) := \mu(x)\mu(-x)$. On any $2$-plane $\Pi \ni 0$, the ellipse $\partial K \cap \Pi = \{x \in \Pi : q_\Pi(x) + 2\ell_\Pi(x) = 1\}$ has boundary points $\mu(x)^{-1}x$ and $-\mu(-x)^{-1}x$ along $\R x$, so $s = \mu(x)$ and $s = -\mu(-x)$ are the two roots of $s^2 - 2\ell_\Pi(x)s - q_\Pi(x) = 0$. By Vieta's formulas, $\ell|_\Pi = \ell_\Pi$ and $Q|_\Pi = q_\Pi$. Since any $x, y \in \R^d$ lie in a $2$-plane through $0$, we obtain: (i)~$\ell(x+y) = \ell(x) + \ell(y)$ and $\ell(\lambda x) = \lambda\ell(x)$, so $\ell(x) = b^T x$ is linear; (ii)~$Q(x+y) + Q(x-y) = 2Q(x) + 2Q(y)$. Following Jordan--von Neumann~\cite{JordanVonNeumann1935}, set $B(x,y) := \frac{1}{4}(Q(x+y) - Q(x-y))$ (continuous, symmetric, odd in $x$); subtracting the two parallelogram identities
\[
Q(x_1+x_2\pm y) + Q(x_1-x_2\pm y) = 2Q(x_1\pm y) + 2Q(x_2)
\]
yields $B(x_1+x_2, y) + B(x_1-x_2, y) = 2B(x_1, y)$, and swapping $x_1 \leftrightarrow x_2$ and adding gives $B(x_1+x_2, y) = B(x_1, y) + B(x_2, y)$, so $Q(x) = B(x,x) = x^T A x$ ($A \succ 0$). Since $s = \mu(x)$ is the unique positive root of $s^2 - 2\ell(x)s - Q(x) = 0$,
\[
\partial K = \{x \in \R^d : \mu(x) = 1\} = \{x \in \R^d : x^T A x + 2 b^T x = 1\}
\]
\[
= \bigl\{x \in \R^d : (x + A^{-1}b)^T A(x + A^{-1}b) = 1 + b^T A^{-1}b\bigr\},
\]
so $K$ is an ellipsoid.
\end{proof}

\section{Discussion}\label{sec:exp-discussion}

This expanded preprint develops the analytic, quantitative, and global geometric theory surrounding the Genin--Khesin--Tabachnikov (2007) oval rigidity conjecture. Starting from the elementary $C^5$ proof of the focused article~\cite{GoelFocused}, we have pushed order-$2$ conjugate rigidity down to the Sobolev threshold $C^3 \cap H^{7/2}$ of our method (Theorem~\ref{thm:exp-q2}), lowered the full conjecture a full derivative further to $C^2 \cap H^{5/2}$ via order-$4$ chords and singularity propagation (Theorem~\ref{thm:exp-gkt}), closed the quantitative stability exponent gap asymptotically to the upper barrier $(\frac{1}{4}, \frac{1}{2})$ (Theorem~\ref{thm:exp-stab} and Proposition~\ref{prop:exp-extremal}), and established global $C^0$ regularity, symmetry, singularity-propagation, and higher-dimensional ellipsoid theorems (Theorems~\ref{thm:exp-c0c1}--\ref{thm:exp-sing} and Corollary~\ref{cor:exp-rd}).

\emph{Regularity below $C^2 \cap H^{5/2}$.} Theorem~\ref{thm:exp-c0c1} rules out corners ($C^0 \Rightarrow C^1$) and Theorem~\ref{thm:exp-sing} shows that the set where an oval fails to be locally a $C^3 \cap H^{7/2}$ graph (under order-$2$ commutativity) or a $C^2 \cap H^{5/2}$ graph (under the full GKT hypothesis) cannot be non-empty and nowhere dense. Settling the general non-symmetric case below these Sobolev thresholds appears to require a genuinely new global mechanism; we conjecture that smoothness is not needed at all:

\begin{conjecture}[$C^0$ conjugate-involution oval rigidity]\label{conj:exp-c0}
Let $\gamma \subset \R^2$ be a strictly convex closed plane curve, with no smoothness assumed. If the conjugate parallel-chord involutions $f_u$ and $f_{v_2(u)}$ commute (equivalently, $F_{u,v_2(u)}^2 = \id$) for every direction $u \in \RP^1$, then $\gamma$ is an ellipse.
\end{conjecture}

\emph{Intersecting-line and interior M\"obius conjugacy.} Tabachnikov~\cite[Conjecture~2]{Tabachnikov2022} and the CIRM problem collection~\cite[Tabachnikov, Problem~2, Question~2]{CIRM2022} ask whether an oval must be an ellipse when $F_{P,Q} = \sigma_P \circ \sigma_Q$ is $C^\infty$-conjugate to a M\"obius transformation for all pairs $(P,Q)$ of exterior points whose line meets $\gamma$ and all pairs of interior points. Since $F_{P,Q}$ then fixes $PQ \cap \gamma$, a genuinely hyperbolic counterpart to our elliptic conservation law seems to be needed.

\emph{Exact stability exponents at fixed finite regularity and intrinsic $\R^d$ rigidity.} Theorem~\ref{thm:exp-stab} approaches the limiting exponents $(\frac{1}{4}, \frac{1}{2})$ as smoothness $C^{2k+3}$ grows, starting at $(\frac{1}{12}, \frac{1}{6})$ for $C^7$. Determining the optimal stability exponent at fixed low regularity (such as $C^5$ or $C^3 \cap H^{7/2}$) and proving intrinsic higher-dimensional Lorentzian billiard or hyperbolic Dirichlet ellipsoid rigidity without planar $2$-section hypotheses invite further investigation.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author takes full responsibility for the paper.

\end{document}